\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,float}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\St}{\mathfrak S}
\newcommand{\AffSt}{\widetilde{\mathfrak S}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Res}{\operatorname{Res}}

\title{Proto-Gelfand Reflection Subgroups\\
and Their Finite Covers in Affine Type \(A\)}
\author{Yifeng Zhang\\
School of Mathematical Sciences\\
South China Normal University\\
{\tt calvinz314159@gmail.com}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
A subgroup is proto-Gelfand if, in every finite quotient of the ambient group, the action on the cosets of its image is multiplicity-free.
Proto-Gelfand double covers have been constructed in affine types \(A\), \(B\), and \(C\).
In affine type \(A\), we determine which reflection subgroups are proto-Gelfand and which admit a proto-Gelfand finite cover.
We classify all proto-Gelfand double covers, answering the index-two case of Hegedüs’s question in affine type \(A\).
\end{abstract}

\section{Introduction}

For a finite group \(G\) and a subgroup \(J\), we call \((G,J)\) a
\emph{Gelfand pair} and \(J\) a \emph{Gelfand subgroup} if every
irreducible complex representation of \(G\) occurs at most once in
the permutation representation on \(G/J\).
Equivalently, the convolution algebra of \(J\)-bi-invariant functions on
\(G\) is commutative~\cite{CSTFinite}. For a subgroup \(H\) of a possibly
infinite group \(\Gamma\), the pair \((\Gamma,H)\), or simply \(H\), is
\emph{proto-Gelfand} if \((\varphi(\Gamma),\varphi(H))\) is a Gelfand
pair for every homomorphism \(\varphi\) with finite image. A
\emph{finite cover} of \(H\) is an overgroup \(H\le K\le\Gamma\) with
\([K:H]<\infty\), and it is a \emph{double cover} if \([K:H]=2\).

In a Coxeter group, a reflection is a conjugate of a simple reflection.
A subgroup generated by reflections is a \emph{reflection subgroup}.
Deodhar and Dyer showed that such a subgroup has its own Coxeter
system~\cite{Deodhar,Dyer}. Tumarkin and Felikson classified reflection
subgroups of discrete Euclidean reflection groups~\cite{TumarkinFelikson},
and Dyer and Lehrer parametrized the reflection subgroups of finite and
affine Weyl groups by root data~\cite{DyerLehrer}. For a standard
parabolic subgroup, generated by a subset of the simple reflections,
Curtis, Iwahori and Kilmoyer gave a commutativity test in a finite
Weyl group. The double-coset algebra is commutative exactly when the
representative of least length in each double coset equals its
inverse~\cite[Theorem~3.1]{CurtisIwahoriKilmoyer}.
Abramenko, Parkinson and Van Maldeghem classified the commutative
parabolic Hecke algebras for Coxeter systems with a finite parabolic
subgroup~\cite{AbramenkoParkinsonVanMaldeghem}.

An action by flips led to the question considered here. Adin, Firer
and Roichman constructed a transitive action of an affine Weyl group
of type \(C\) by diagonal flips on certain colored triangulations of
a polygon~\cite{AdinFirerRoichman}. Adin, Heged\"us and Roichman
subsequently constructed proto-Gelfand subgroups in affine types
\(B\) and \(C\). They asked which reflection subgroups of Coxeter
groups, or which of their double covers, are proto-Gelfand%
~\cite[Problem~6.2]{AdinHegedusRoichman}. Heged\"us asked the
corresponding question for arbitrary finite covers in affine Weyl
groups~\cite[Question~1.6]{Hegedus}. In type \(A\) he treated two
full affine components. For unequal component sizes the subgroup itself
is proto-Gelfand. For equal sizes, adjoining the permutation that
exchanges the components gives a proto-Gelfand double cover%
~\cite[Corollary~1.3 and Remark~2.4]{Hegedus}.

In type \(A\), the finite quotients bring two classes of permutation
representations into the problem. The first comes from the action of a
symmetric group on set partitions. Saxl studied multiplicity-free
permutation representations of symmetric groups~\cite{Saxl}. Godsil
and Meagher classified them in all degrees~\cite{GodsilMeagher}, and
Wildon obtained an independent classification in degree at least
\(66\)~\cite{Wildon}. Turek treated induction of arbitrary irreducible
subgroup characters~\cite{Turek}. For partitions into equally sized
blocks, the permutation modules are the Foulkes modules studied by
Paget and Wildon~\cite{PagetWildon}. When each block has size two,
these partitions are perfect matchings, whose permutation action was
studied by Srinivasan~\cite{Srinivasan}. We use the symmetric-group
classification for equal blocks and the Pieri rule for the action on
subsets of a given size~\cite{JamesKerber,Macdonald}.

The second class comes from a finite abelian group of translations
acted on by coordinate permutations. Mackey's restriction formula for
induced representations~\cite{Mackey} and the little-group
construction~\cite{Serre} express the relevant multiplicities in terms
of stabilizers of translation characters. Ceccherini-Silberstein,
Scarabotti and Tolli gave a Gelfand criterion for subgroups that split
along the two factors~\cite{CSST}. Among complex reflection groups,
Mizukawa studied the Gelfand pair formed by a wreath product of a
finite cyclic group with a symmetric group and its subgroup of
coordinate permutations~\cite{Mizukawa}.
Van Haastrecht treated the one-block pair used here~\cite{vanHaastrecht},
and Marberg's wreath-product construction supplies a second model for
blocks of size two~\cite{Marberg}. General finite covers also allow a
permutation lift to carry a translation, and our criterion keeps track
of this translation when computing multiplicities.

We treat the affine symmetric group
\[
 \AffSt_n=Q_n\rtimes\St_n,\qquad
 Q_n=\{x\in\mathbb Z^n:\textstyle\sum_i x_i=0\},\qquad n\ge2,
\]
where the symmetric group \(\St_n\) permutes coordinates. We call
the image of a subgroup under the projection \((q,w)\mapsto w\) onto
the finite Weyl group \(\St_n\) its \emph{Weyl image}.
For \(B\subseteq[n]=\{1,\ldots,n\}\), let \(Q_B\) be the zero-sum
lattice supported on \(B\) and \(\St_B\) the group of permutations
supported on \(B\). An \emph{extended translation} means conjugation
by translation through a real zero-sum vector whose coordinate
differences are integers. By the parametrization of Dyer and
Lehrer~\cite{DyerLehrer}, for each reflection subgroup there are a
partition \(\mathcal B\) of \([n]\) and integers \(d_B\ge0\) such that
an extended translation carries the subgroup to
\[
 H=\Bigl(\bigoplus_{B\in\mathcal B}d_B Q_B\Bigr)
       \rtimes\prod_{B\in\mathcal B}\St_B .
\]
We call \(d_B\) the \emph{step} of \(B\) and set it equal to zero for singletons.
A nonsingleton block of step zero gives a finite symmetric group, and
step one gives the full affine group on the block. The original blocks
and their steps determine the double-cover classification below.

To test whether \(H\) admits a proto-Gelfand finite cover, form the
\emph{reduced partition} \(\mathcal A\) by retaining each positive-step
block and splitting each zero-step block into singletons. Put
\(C_{\mathcal A}=\bigoplus_{B\in\mathcal A}Q_B\), and let
\(N_{\mathcal A}\) be the subgroup of \(\St_n\) preserving
\(\mathcal A\) as a partition. The \emph{profile} of a partition is the
multiset of its block sizes. In a profile \(s^c\) denotes \(c\) blocks
of size \(s\). A profile is \emph{admissible} if it occurs in
Table~\ref{tab:admissible-profiles}.

\begin{table}[H]
\centering
\caption{Reduced block profiles for which \(H\) admits a proto-Gelfand
finite cover. All parameters are positive integers.}
\label{tab:admissible-profiles}
\begin{tabular}{@{}ll@{}}
\toprule
Block sizes & Conditions\\
\midrule
\(s^c\) & \(\min(s,c)\le2\) or \((s,c)\in\{(3,3),(3,4),(4,3),(5,3)\}\)\\
\((s,t)\) & \(2\le s<t\)\\
\((1^c,t)\) & \(1\le c<t\)\\
\((1,t^d)\) & \(t,d\ge2\) and \(\min(t,d)=2\)\\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}[Proto-Gelfand reflection subgroups and covers]\label{thm:intro}
Let \(H\le\AffSt_n\) be a reflection subgroup in the block form above.
\begin{enumerate}[label=\textup{(\roman*)},ref=(\roman*)]
\item\label{item:main-reflection} \(H\) is proto-Gelfand exactly when it has one block, or has two
blocks of unequal sizes and the larger block has step one.
\item\label{item:main-existence} \(H\) has a proto-Gelfand finite cover exactly when \(\mathcal A\)
has admissible profile. In that case \(C_{\mathcal A}\rtimes N_{\mathcal A}\)
is such a cover, and every such cover projects onto \(N_{\mathcal A}\).
If every nonsingleton block of \(H\) has step one, every such cover is
obtained from this subgroup by an extended translation preserving \(H\).
\item\label{item:main-double} \(H\) admits a proto-Gelfand double cover precisely in the
following three cases, stated for the original partition \(\mathcal B\).
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item There is a single block of even size and positive even step, or there are two blocks of sizes \(a<b\), with \(a\) even, the smaller
block of positive even step and the larger block of step one.
\item There are two blocks of sizes \(a<b\), with \(a\) odd and \(b\)
even. The larger block has step two. The smaller block is a singleton
or has positive odd step.
\item Every nonsingleton block has step one, and the profile is
\((s,s)\) with \(s\ge1\), \((1,s,s)\) with \(s\ge2\), or
\((1,1,t)\) with \(t\ge3\).
\end{enumerate}
In \textup{(a)} and \textup{(b)} the cover is unique as an overgroup
of \(H\). In \textup{(c)} all double covers with the property are
conjugate by extended translations preserving \(H\).
The least index of a proto-Gelfand cover is one in \textup{(a)}
and two in \textup{(b)} and \textup{(c)}.
\end{enumerate}
\end{theorem}

In affine type \(A\), parts~\ref{item:main-reflection}
and~\ref{item:main-double} of Theorem~\ref{thm:intro} answer
Problem~6.2 of Adin, Heged\"us and Roichman~\cite{AdinHegedusRoichman}
by determining, for each reflection subgroup \(H\), whether \(H\) is
proto-Gelfand and which of its double covers are proto-Gelfand.
For arbitrary finite covers in Heged\"us's
Question~1.6~\cite{Hegedus}, part~\ref{item:main-existence} determines
exactly which reflection subgroups admit a proto-Gelfand finite cover.
Theorem~\ref{thm:general-cover-criterion} decides whether a specified
finite cover has this property.

Section~\ref{sec:prelim} recalls the structure of affine reflection
subgroups and the representation theory of the finite quotients.
Section~\ref{sec:reflection} proves the classification in part~\ref{item:main-reflection}.
Section~\ref{sec:allcovers} gives a normal form for finite covers
and proves the finite-cover criterion.
Section~\ref{sec:extensions} proves part~\ref{item:main-existence}
by classifying the admissible profiles.
Section~\ref{sec:cover-indices} determines the minimum cover index
and proves the double-cover classification in part~\ref{item:main-double}.

\section*{AI disclosure}
During the preparation of this work, OpenAI ChatGPT and Codex were used to assist with literature searches, proof drafting and revision, the development of computational checks, and manuscript preparation.
The computational methods and their verification records are identified in the text and the accompanying archive.
The author is responsible for the content of the submitted manuscript.

\section{Preliminary}
\label{sec:prelim}

\subsection{Affine type \texorpdfstring{\(A\)}{A} and reflection subgroups}
\label{sec:affine-roots}

Fix \(n\ge2\), write \([n]=\{1,\ldots,n\}\), let \(e_i\) be the \(i\)th coordinate
vector, and give \(\mathbb R^n\) its usual inner product. Put
\[
 V=\left\{x\in\mathbb R^n:\sum_i x_i=0\right\},
 \qquad
 \Phi=\{e_i-e_j:i\ne j\}\subset V.
\]
This is the root system of type \(A_{n-1}\). Its root and coroot
lattices are both \(Q_n=V\cap\mathbb Z^n\), and its finite Weyl
group is \(\St_n\). For \(B\subseteq[n]\), write
\(Q_B=\{x\in Q_n:x_i=0\text{ for }i\notin B\}\) and let
\(\St_B\) permute \(B\) and fix its complement pointwise.
We take \(Q_1=\{0\}\) and \(\St_0=\St_1=\{1\}\).
Write \((x,w)\) for the affine map \(v\mapsto x+wv\). Then
\((x,w)(y,u)=(x+wy,wu)\), and the affine Weyl group is
\(\AffSt_n=Q_n\rtimes\St_n\). The image of a subgroup under
the projection \((x,w)\mapsto w\) is its Weyl image. The affine
reflections are the maps
\(v\mapsto v-(v_i-v_j-k)(e_i-e_j)\) for \(i\ne j\) and
\(k\in\mathbb Z\). The coweight lattice is
\[
 P_n=\{c\in V:c_i-c_j\in\mathbb Z\text{ for all }i,j\}.
\]
The extended affine Weyl group \(P_n\rtimes\St_n\) acts on
\(\AffSt_n\) by conjugation. In particular \((c,1)\), with \(c\in P_n\),
sends \((x,w)\) to \((x+c-wc,w)\). See
Humphreys~\cite[Chapters~1 and~4]{Humphreys} for these realizations.

A reflection subgroup is a subgroup generated by affine reflections.
For a root subsystem \(\Psi\subseteq\Phi\) (a subset closed under
the reflections in its own roots), write \(W_\Psi\) for the group
they generate. In type \(A\), reflection in \(e_i-e_j\) interchanges
coordinates \(i\) and \(j\). Hence \(i=j\) or \(e_i-e_j\in\Psi\)
defines an equivalence relation, and the roots supported on each
nonsingleton class form an irreducible component.
For a component \(\Psi_i\), the coroot lattice is
\(Q(\Psi_i)=\mathbb Z\Psi_i\), and its coweight
lattice \(P(\Psi_i)\) consists of the vectors in \(\mathbb R\Psi_i\)
having integral inner product with every root of \(\Psi_i\).

\begin{theorem}[Dyer--Lehrer]\label{thm:DL-prelim}
For every reflection subgroup \(H\le\AffSt_n\) there are a root
subsystem \(\Psi\subseteq\Phi\) with irreducible components
\(\Psi_i\), integers \(d_i\ge0\), and an offset
\(b\in\bigoplus_iP(\Psi_i)\) such that
\[
 H=\left\{(b-wb+y,w): w\in W_\Psi,\quad
                    y\in\bigoplus_i d_iQ(\Psi_i)\right\}.
\]
\end{theorem}
This is the simply-laced specialization of
\cite[Theorem~4 and Proposition~7]{DyerLehrer}. In that
parametrization the offset is a coset modulo
\(\bigoplus_i d_iP(\Psi_i)\), and \(b\) is any representative.

\subsection{Gelfand pairs, congruence quotients and the color model}
\label{sec:congruence}

For a finite group \(G\) and a subgroup \(K\), write
\(\mathbb C[G/K]=\Ind_K^G\mathbf1\) for the permutation module on
the left cosets, induced from the trivial representation of \(K\).
The pair \((G,K)\) is a \emph{Gelfand pair} if this module is
multiplicity-free, that is, each irreducible constituent occurs at
most once. Equivalently, the double-coset convolution algebra
\(\mathbb C[K\backslash G/K]\) is commutative~\cite{CSTFinite}.
Inflation means pulling a representation back along a quotient map.
Following Adin--Heged\"us--Roichman
\cite{AdinHegedusRoichman}, a pair \((\Gamma,K)\) with \(\Gamma\)
possibly infinite is \emph{proto-Gelfand} if every finite image of the
pair is a Gelfand pair. We write \(\Irr(G)\) for the irreducible
complex characters of \(G\) and \([\chi,\psi]_G\) for the usual
character inner product. In particular, Frobenius reciprocity gives
\([\Ind_K^G\mathbf1,\chi]_G=\dim V_\chi^K\), where \(V_\chi^K\)
is the subspace fixed by \(K\) in a representation of character
\(\chi\)~\cite[Chapter~7]{Serre}. By transitivity of induction, for
\(J\le K\le G\) a repeated constituent of \(\Ind_J^K\mathbf1\)
induces repeated constituents in \(\Ind_J^G\mathbf1\).

An \emph{orbital} is an orbit of the diagonal action of
\(G\) on \(G/K\times G/K\). The zero-one matrices of the orbitals
form a basis of \(\operatorname{End}_G(\mathbb C[G/K])\), since
a matrix commutes with the permutation action exactly when its entries
are constant on each orbital. Hence \((G,K)\) is Gelfand precisely
when these matrices commute pairwise~\cite{CSTFinite}.

For \(m\geq1\), put
\[
 A_{n,m}=Q_n/mQ_n,\qquad
 G_{n,m}=A_{n,m}\rtimes\St_n .
\]
For \(d\mid m\), the complex reflection group \(G(m,d,n)\) consists
of monomial matrices whose nonzero entries are \(m\)th roots of unity
and whose product of nonzero entries is an \((m/d)\)th root of unity.
Identifying an exponent vector modulo \(m\) with the corresponding
diagonal matrix gives \(G_{n,m}\cong G(m,m,n)\).

For subgroups \(J\leq K\) of a finite group \(L\), pullback along
\(L/J\to L/K\) embeds \(\mathbb C[L/K]\) in \(\mathbb C[L/J]\) as
the functions constant on the fibers. Thus if \((L,J)\) is a
Gelfand pair, so is \((L,K)\). We use this observation in two forms.

\begin{lemma}\label{lem:quotient}
Let \(L\) be a finite group, \(J\leq L\), and \(M\triangleleft L\).
If \((L,J)\) is a Gelfand pair, then
\((L/M,JM/M)\) is a Gelfand pair.
\end{lemma}

\begin{proof}
Apply the observation with \(K=JM\). The resulting module
\(\mathbb C[L/JM]\) is inflated from the permutation module of
\((L/M,JM/M)\), so the latter is multiplicity-free.
\end{proof}

\begin{lemma}[Overgroup inheritance]\label{lem:overgroup}
Let \(\Gamma\) be any group and let \(H\leq K\leq\Gamma\).  If
\((\Gamma,H)\) is proto-Gelfand, then \((\Gamma,K)\) is
proto-Gelfand.
\end{lemma}

\begin{proof}
For every finite image \(\varphi(\Gamma)\), apply the same observation
to \(\varphi(H)\leq\varphi(K)\leq\varphi(\Gamma)\).
\end{proof}

\begin{proposition}[Congruence reduction]\label{prop:congruence}
For every subgroup \(H\leq\AffSt_n\), the following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
 \item \((\AffSt_n,H)\) is proto-Gelfand;
 \item \((G_{n,m},H_m)\) is a Gelfand pair for every \(m\geq1\),
       where \(H_m\) is the image of \(H\) in \(G_{n,m}\).
\end{enumerate}
\end{proposition}

\begin{proof}
The implication (i)\(\Rightarrow\)(ii) follows from the definition.
Conversely, let \(\varphi:\AffSt_n\to F\) have finite image and put
\(N=\ker\varphi\).  The lattice \(N\cap Q_n\) has finite index in
\(Q_n\), hence contains \(mQ_n\) for some \(m\geq1\).  Therefore
\(\varphi\) factors through \(G_{n,m}\).  The image pair
\((\varphi(\AffSt_n),\varphi(H))\) is a quotient of
\((G_{n,m},H_m)\), and is Gelfand by Lemma~\ref{lem:quotient}.
\end{proof}

A linear character of a group is a homomorphism to \(\mathbb C^\times\).
For a finite abelian group \(A\), write \(\widehat A=\Hom(A,\mathbb C^\times)\)
for its character group. The annihilator of \(C\leq A\) is
\(C^\perp=\{\theta\in\widehat A:\theta|_C=1\}\).
If a group \(W\) acts on \(A\), it acts on \(\widehat A\) by
\((w\theta)(a)=\theta(w^{-1}a)\). Write \(W_\theta\) for the stabilizer
of \(\theta\). For \(A=A_{n,m}\), both the characters and the
annihilators of the block lattices can be described in terms of colors.

\begin{lemma}[Color model]\label{lem:colors}
Let \(\zeta_m=\exp(2\pi i/m)\).  The map
\[
 z=(z_1,\ldots,z_n)\longmapsto
 \theta_z,\qquad
 \theta_z(x)=\zeta_m^{\sum_i z_ix_i},
\]
induces an \(\St_n\)-equivariant isomorphism
\[
 (\mathbb Z/m\mathbb Z)^n/
   \langle(1,\ldots,1)\rangle
 \ \xrightarrow{\ \sim\ }\ \widehat{A_{n,m}}.
\]
For a partition \(\mathcal B\) of \([n]\) with block steps \(d_B\),
let \(C_m\) be the image of \(\bigoplus_{B\in\mathcal B}d_BQ_B\)
in \(A_{n,m}\). Then
\(\theta_z\in C_m^\perp\) if and only if
\[
 d_B(z_i-z_j)=0\pmod m
 \qquad\text{for all \(B\in\mathcal B\) and \(i,j\in B\)}.
\]
\end{lemma}

\begin{proof}
The vectors \(e_i-e_n\), \(1\le i<n\), form a basis of \(Q_n\).
Their values under \(\theta_z\) are \(\zeta_m^{z_i-z_n}\).
These values can be prescribed independently, so every character
occurs, and the kernel consists of the constant vectors.
Permuting coordinates preserves the pairing defining \(\theta_z\).
The second assertion follows by evaluating \(\theta_z\) on
\(d_B(e_i-e_j)\), which generate \(d_BQ_B\).
\end{proof}

Thus elements of \(\widehat{A_{n,m}}\) are \(m\)-colorings modulo
addition of the same residue to every coordinate. A permutation fixes
\(\theta_z\) precisely when it sends \(z\) to \(z+(a,\ldots,a)\)
for some residue \(a\) modulo \(m\).

\subsection{The little-group criterion for finite semidirect products}
\label{sec:little}

For a group \(U\) acting on an abelian group \(M\), we write
\(Z^1(U,M)\) for the set of maps \(b:U\to M\) satisfying
\[
 b(uv)=b(u)+u b(v).
\]
Such a map is a \emph{1-cocycle}. For a subgroup of a finite
semidirect product, the cocycle recording the translation parts of
its elements determines the characters in the multiplicity formula.

\begin{proposition}[Affine little-group criterion]
\label{prop:affine-little}
Let \(A\) be a finite abelian group, let \(W\) be a finite group
acting on \(A\), and let \(K\leq A\rtimes W\).  Put
\[
 C=K\cap A,\qquad U=\operatorname{pr}_W(K).
\]
Conjugation by a lift of \(u\in U\) preserves \(C\), so \(U\) acts
on \(A/C\). Let \(b(u)\in A/C\) be the unique coset for which
\((a,u)\in K\) implies \(a+C=b(u)\).  Then \(b\in Z^1(U,A/C)\).
For \(\theta\in C^\perp\), define
\[
 U_\theta=U\cap W_\theta,
 \qquad
 \lambda_\theta(u)=\theta(b(u))
 \quad(u\in U_\theta).
\]
Here \(\theta\) descends to \(A/C\), and \(\lambda_\theta\) is a
linear character of \(U_\theta\).

Fix a \(W\)-orbit \(\mathcal O\subseteq\widehat A\) meeting
\(C^\perp\), choose \(\theta_0\in\mathcal O\), and choose
\(\eta_1,\ldots,\eta_r\) representing the \(U\)-orbits in
\(\mathcal O\cap C^\perp\).  For each \(i\), choose \(x_i\in W\)
with \(\eta_i=x_i\theta_0\), and put
\[
 J_i=x_i^{-1}U_{\eta_i}x_i\leq W_{\theta_0},
\]
with
\[
 \lambda_i(x_i^{-1}ux_i)=\lambda_{\eta_i}(u)
 \qquad(u\in U_{\eta_i}).
\]
Define the \emph{Mackey packet}
\begin{equation}\label{eq:mackey-packet}
 \Xi_{\mathcal O}
 =
 \sum_{i=1}^{r}
 \Ind_{J_i}^{W_{\theta_0}}\lambda_i^{-1}.
\end{equation}
Then \((A\rtimes W,K)\) is a Gelfand pair if and only if every
\(\Xi_{\mathcal O}\) is multiplicity-free.
\end{proposition}

\begin{proof}
The map \(b\) is a cocycle because multiplication in \(K\) gives
\[
 b(uv)=b(u)+u b(v)\pmod C.
\]
If \(u,v\in U_\theta\), then \(\theta(ub(v))=\theta(b(v))\), so
\(\lambda_\theta\) is a homomorphism.

Extend \(\theta_0\) to a character \(\widetilde\theta_0\) of
\(A\rtimes W_{\theta_0}\) by making it trivial on \(W_{\theta_0}\).
Taking one \(\theta_0\) from each \(W\)-orbit in \(\widehat A\), the
little-group parametrization~\cite[Section~8.2]{Serre} gives all
irreducible representations of
\(A\rtimes W\), up to equivalence, in the following form, with
\(\rho\in\Irr(W_{\theta_0})\).
\[
 \pi_{\theta_0,\rho}
 =
 \Ind_{A\rtimes W_{\theta_0}}^{A\rtimes W}
   (\widetilde\theta_0\otimes\rho).
\]
\(\rho\) is inflated along \(A\rtimes W_{\theta_0}\to W_{\theta_0}\).
Mackey's restriction formula~\cite{Mackey,Serre} indexes the
summands on restriction to \(K\) by \(U\backslash W/W_{\theta_0}\).
A double coset represented by
\(x\in W\) can contribute to
\(\Hom_K(\mathbf1,\pi_{\theta_0,\rho})\) only if
\(x\theta_0\in C^\perp\), since \(C\) acts by \(x\theta_0|_C\)
on the inducing space for this summand. When this holds, put
\(\eta=x\theta_0\). The intersection \(K\cap(A\rtimes W_\eta)\)
projects onto \(U_\eta\) with kernel \(C\). On a lift of \(u\in U_\eta\)
the abelian factor contributes \(\lambda_\eta(u)\), so a fixed vector
corresponds to a \(\lambda_\eta^{-1}\)-vector in the transported
representation \(\rho\). Frobenius
reciprocity therefore gives the contribution
\[
 \left[
 \rho,
 \Ind_{x^{-1}U_\eta x}^{W_{\theta_0}}
       (\lambda_\eta^x)^{-1}
 \right],
 \qquad \lambda_\eta^x(g)=\lambda_\eta(xgx^{-1}).
\]
Summing over the \(U\)-orbits in
\(\mathcal O\cap C^\perp\) gives
\[
 [\Ind_K^{A\rtimes W}\mathbf1,\pi_{\theta_0,\rho}]
 =
 [\Xi_{\mathcal O},\rho].
\]
Thus all multiplicities are at most one precisely when every packet
\eqref{eq:mackey-packet} is multiplicity-free.
\end{proof}

An extension \(K\to U\) is \emph{split} if its projection has a
homomorphic right inverse. When \(b=0\), the pure lifts
\(u\mapsto(0,u)\) give such an inverse. In this case the formula
recovers the criterion of Ceccherini-Silberstein, Scarabotti and
Tolli~\cite[Corollary~4.8]{CSST}.

\begin{corollary}[Split form]\label{cor:split-little}
In Proposition~\ref{prop:affine-little}, suppose
\(K=C\rtimes U\).  Then \((A\rtimes W,K)\) is a Gelfand pair if and
only if, for every \(W\)-orbit \(\mathcal O\),
\begin{enumerate}[label=\textup{(\alph*)}]
 \item \(\mathcal O\cap C^\perp\) is empty or a single \(U\)-orbit;
 \item for every \(\theta\in\mathcal O\cap C^\perp\), the pair
       \((W_\theta,U_\theta)\) is a Gelfand pair.
\end{enumerate}
\end{corollary}

\begin{proof}
Here all \(\lambda_\theta\) are trivial.  If a packet contains at
least two summands, the trivial character of \(W_{\theta_0}\) occurs
in each induced permutation character, hence with multiplicity at
least two.  If there is one summand, multiplicity-freeness is exactly
the Gelfand property of the stabilizer pair.
\end{proof}

\subsection{Gelfand pairs in symmetric groups and complex reflection groups}

For reflection subgroups with one block, we use van Haastrecht's
result~\cite[Proposition~2.10]{vanHaastrecht}:
\begin{equation}\label{eq:complex-reflection-gelfand}
 (G(g,g,n),\St_n)\quad\text{is a Gelfand pair for every }g,n\geq1.
\end{equation}

For a product of finite groups, the irreducible representations are
the external tensor products \(\boxtimes_i V_i\) of irreducibles of
the factors, with each group acting on its own tensor factor~\cite{Serre}.
For \(J\le G\), its normalizer is \(N_G(J)=\{g\in G:gJg^{-1}=J\}\).
The Young subgroup determined by disjoint
blocks \(B\) is \(\prod_B\St_B\). For \(u\) blocks of size \(s\),
their setwise stabilizer in \(\St_{su}\) is the wreath product
\(\St_s\wr\St_u=\St_s^u\rtimes\St_u\), where the second group
permutes the \(u\) factors.

We use the usual parametrization of \(\Irr(\St_n)\) by partitions
\(\lambda\vdash n\), writing \(S^\lambda\) for the corresponding
Specht module~\cite{JamesKerber}. In particular,
\(S^{(n-1,1)}\) is the subspace of \(\mathbb C^n\) of coordinate sum
zero with its natural permutation action. The following
special case of the Pieri rule holds for \(p,q\ge0\) with \(p+q>0\):
\begin{equation}\label{eq:pieri-prelim}
 \Ind_{\St_p\times\St_q}^{\St_{p+q}}\mathbf1
 =\bigoplus_{j=0}^{\min(p,q)}S^{(p+q-j,j)}.
\end{equation}
Here a trailing zero part is omitted. For the rule, see
James--Kerber~\cite[Chapter~2]{JamesKerber} or
Macdonald~\cite[Chapter~I]{Macdonald}. In particular,
\((\St_{p+q},\St_p\times\St_q)\) is a Gelfand pair.
If \(L\le\St_n\) has \(o_j\) orbits on the \(j\)-subsets of
\([n]\), put \(o_0=1\). The dimension of the \(L\)-fixed space in
the permutation module on \(j\)-subsets is \(o_j\). Subtracting
the Pieri decomposition for \((j-1)\)-subsets from that for
\(j\)-subsets therefore gives
\begin{equation}\label{eq:subset-orbit-difference}
 \dim (S^{(n-j,j)})^L=o_j-o_{j-1}
 \qquad(1\le j\le n/2).
\end{equation}

For imprimitive subgroups of symmetric groups, the relevant part of
the Godsil--Meagher classification~\cite[Table~2]{GodsilMeagher} says
that
\begin{equation}\label{eq:GM-wreath-list}
 (\St_{su},\St_s\wr\St_u)
\end{equation}
is a Gelfand pair precisely when \(s=1\), \(u=1\), \(s=2\),
\(u=2\), or
\[
 (s,u)\in\{(3,3),(3,4),(4,3),(5,3)\}.
\]
This classification develops earlier work on multiplicity-free
permutation representations, notably Saxl~\cite{Saxl}.

The two fixed-point families used below are given in
\cite[Table~4]{GodsilMeagher}. For \(k\ge2\) both
\begin{equation}\label{eq:fixed-point-wreath-prelim}
 \St_1\times(\St_2\wr\St_k)
 \quad\text{and}\quad
 \St_1\times(\St_k\wr\St_2)
\end{equation}
are Gelfand subgroups of \(\St_{2k+1}\).

There is also a wreath-product result for pairs of coordinates.
Write \(R_m=\mathbb Z/m\mathbb Z\) additively and let
\(P=\St_2\wr\St_c\) stabilize the pairs
\(\{1,2\},\ldots,\{2c-1,2c\}\). Put
\(U=\{(u_1,-u_1,\ldots,u_c,-u_c):u_i\in R_m\}\).
For inversion on \(R_m\), Marberg's
result~\cite[Proposition~4.1]{Marberg} gives the Gelfand pair
\begin{equation}\label{eq:marberg-prelim}
 (G(m,1,2c),U\rtimes P)\qquad(m,c\ge1).
\end{equation}

\subsection{Integral lattices and cocycles}\label{sec:lattice-tools}

For a sublattice \(T\) of a free abelian group \(Q\) of finite rank,
its saturation in \(Q\) is
\(Q\cap(\mathbb Q T)=\{x\in Q:kx\in T\text{ for some }k\ge1\}\).
Thus \(T\) is saturated if and only if \(Q/T\) is torsion-free. For
an abelian group \(A\) and an integer \(k\ge1\), write
\(A[k]=\{a\in A:ka=0\}\). If \(A\) is finite, its exponent is the
least \(k\ge1\) with \(A[k]=A\).
The map \(t\mapsto\exp(2\pi i t)\) identifies \(\mathbb Q/\mathbb Z\)
with the group \(\mu_\infty\) of complex roots of unity. A character
\(\theta:Q\to\mu_\infty\) has finite order because \(Q\) has finite rank.
Its order divides \(m\) exactly when \(\theta\) factors through \(Q/mQ\).

For an integer matrix \(B\), Smith normal form gives computable
integer changes of basis \(U,V\) for which \(UBV\) is diagonal with
positive nonzero entries \(d_1\mid\cdots\mid d_h\), followed by
zeros~\cite{KannanBachem}. It computes kernels, images and quotients
of maps between finitely presented abelian groups. Over
\(\mathbb Q/\mathbb Z\), a system \(Bx=y\) reduces to equations
\(d_i x'_i=y'_i\), consistency conditions from the zero rows, and
free coordinates. Each nonzero diagonal entry gives precisely \(d_i\)
choices for its coordinate.

For a finite quotient \(\pi:J\to F\) of a group with a finite
symmetric generating set \(S\), choose lifts \(t_f\) of \(f\in F\)
with \(t_1=1\). The Schreier generators
\(t_f s t_{f\pi(s)}^{-1}\), for \(f\in F\) and \(s\in S\), generate
\(\ker\pi\)~\cite[Chapter~6]{Sims}. Multiplying these elements along
the successive prefixes of any word in the kernel recovers that word.

For an action of a finite group \(R\) on an abelian group \(M\), the
maps \(r\mapsto rv-v\) for \(v\in M\) are the \emph{coboundaries}.
The quotient of \(Z^1(R,M)\) by these maps is \(H^1(R,M)\).
The maps \(r\mapsto v-rv\) give the same subgroup of coboundaries
and are the sign convention for conjugation by translation through \(v\).
If \(X\) is a finite \(R\)-set, its permutation lattice
\(\mathbb Z^X\) is the sum of the orbit lattices \(\mathbb Z[R/S]\),
where \(S\) runs over the stabilizers of chosen orbit representatives.
Shapiro's lemma~\cite{Brown} identifies \(H^1(R,\mathbb Z[R/S])\)
with \(H^1(S,\mathbb Z)=\Hom(S,\mathbb Z)=0\). Consequently
\begin{equation}\label{eq:permutation-shapiro}
 H^1(R,\mathbb Z^X)=0 .
\end{equation}

\section{Proto-Gelfand reflection subgroups in affine type \texorpdfstring{\(A\)}{A}}
\label{sec:reflection}

For \(c\in P_n\), conjugation by the translation \(t_c=(c,1)\) in the
extended affine Weyl group induces the automorphism
\begin{equation}\label{eq:extended-auto}
 \alpha_c(q,w)=(q+c-wc,w)
 \qquad(q\in Q_n,\ w\in\St_n)
\end{equation}
of \(\AffSt_n\).  It fixes \(Q_n\), and hence every \(mQ_n\),
pointwise.

\begin{proposition}[Type-\(A\) normal form]\label{prop:normalform}
Let \(H\) be a reflection subgroup of \(\AffSt_n\).  There are a set
partition
\(\mathcal B=\{B_1,\ldots,B_r\}\) of \([n]\), integers
\(d_i\geq0\), and \(c\in P_n\) such that
\[
 \alpha_c(H)=H(\mathcal B,\mathbf d):=
 \left(\bigoplus_{i=1}^r d_iQ_{B_i}\right)
 \rtimes\left(\prod_{i=1}^r\St_{B_i}\right).
 \tag{\(\ast\)}\label{eq:normalform}
\]
Here \(d_i=0\) means that the component on \(B_i\) is finite.
For a singleton block we may and shall set \(d_i=0\).
Moreover, \(H\) is proto-Gelfand if and only if
\(H(\mathcal B,\mathbf d)\) is proto-Gelfand.
\end{proposition}

\begin{proof}
Let \(\Psi\) be the finite root subsystem of \(H\) in
Theorem~\ref{thm:DL-prelim}. Its coordinate classes, defined in
Section~\ref{sec:affine-roots}, form the blocks of \(\mathcal B\).
Each nonsingleton block \(B_i\) gives the component
\[
 \Psi_i=\{e_j-e_k:j,k\in B_i,\ j\neq k\}
 \cong A_{|B_i|-1}.
\]
The remaining coordinates give singleton blocks. The same theorem gives an offset
\(b\in\bigoplus_iP(\Psi_i)\) and steps \(d_i\ge0\) such that
\[
 H=\left\{(b-wb+y,w):
       w\in\prod_i\St_{B_i},\quad y\in\bigoplus_i d_iQ_{B_i}\right\}.
\]

Choose a base coordinate \(k_i\) in each block and put
\(z_j=b_{k_i}-b_j\) for \(j\in B_i\), extending \(b\) by zero on
singletons. Coweight coordinates on each block have integral
differences, so \(z\in\mathbb Z^n\). Write
\(c=z-\frac1n(\sum_j z_j)(1,\ldots,1)\). Then \(c\in P_n\), and
\(b+c\) is constant on each block. Every \(w\in\prod_i\St_{B_i}\)
fixes \(b+c\), so
\[
 \alpha_c(b-wb+y,w)=\bigl(y+(b+c)-w(b+c),w\bigr)=(y,w).
\]
This proves \eqref{eq:normalform}.

Finally, \(\alpha_c\) descends to an automorphism of every
\(G_{n,m}\), because it fixes \(mQ_n\).  Hence it preserves the
Gelfand property of every congruence image, and
Proposition~\ref{prop:congruence} proves the last assertion.
\end{proof}

\begin{remark}\label{rem:uniqueness}
The block sizes and their steps in \eqref{eq:normalform} are recorded
up to simultaneous permutation of the blocks. The use of the
coweight lattice to remove offsets is necessary even for finite
reflection subgroups. In \(\AffSt_4\), take the subgroup generated by
\((e_1-e_2,(12))\) and \((0,(34))\). The vector
\(c=(-3,1,1,1)/4\) sends their translation parts to zero under
\(\alpha_c\). Any integral translation \(u\) doing the same would
satisfy \(u_1-u_2=-1\) and \(u_3=u_4\). Its coordinate sum would be
odd, whereas vectors in \(Q_4\) have sum zero.
\end{remark}

\begin{theorem}[Classification]\label{thm:classification}
Let \(H\leq\AffSt_n\) be a reflection subgroup and put it in the
normal form \eqref{eq:normalform}.  Then
\((\AffSt_n,H)\) is proto-Gelfand precisely in one of the following
cases:
\begin{enumerate}[label=\textup{(\arabic*)}]
 \item \(\mathcal B\) has one block;
 \item \(\mathcal B=\{B_1,B_2\}\), with
       \[
       |B_1|<|B_2|\quad\text{and}\quad d_2=1.
       \]
       The step \(d_1\) is arbitrary.
\end{enumerate}
\end{theorem}

\begin{proof}
Write \(r=|\mathcal B|\) and
\(P=P_{\mathcal B}=\prod_i\St_{B_i}\).

\smallskip
\noindent\emph{Three or more blocks.}
Suppose \(r\geq3\).  At \(m=1\), the congruence quotient is
\(\St_n\) and the image of \(H\) is \(P\).  In the standard
representation \(S^{(n-1,1)}\), the \(P\)-fixed space consists of
vectors which are constant on each block and whose total coordinate
sum is zero.  It has dimension \(r-1\).  Frobenius reciprocity gives
\[
 \left[\Ind_P^{\St_n}\mathbf1,S^{(n-1,1)}\right]=r-1>1.
\]
Thus \(H\) is not proto-Gelfand.

\smallskip
\noindent\emph{One block.}
Suppose \(r=1\) and write \(d=d_1\).  In \(G_{n,m}\), the image of
\(dQ_n\) is normal and contained in \(H_m\).  Factoring it out gives
the pair
\[
 \bigl(G(g,g,n),\St_n\bigr),
 \qquad g=\gcd(d,m),
\]
where \(\gcd(0,m)=m\). Indeed, the remaining translation group is
\(Q_n/(dQ_n+mQ_n)=Q_n/gQ_n\), and the original permutation
representation is inflated from the quotient pair. This is a Gelfand pair by
\eqref{eq:complex-reflection-gelfand}.  Hence every one-block
reflection subgroup is proto-Gelfand.

\smallskip
\noindent\emph{Two blocks of equal size.}
Let \(|B_1|=|B_2|=a\). Heged\"us~\cite[Remark~2.4]{Hegedus}
found a modulus-three obstruction for the two full blocks. The following
colorings exhibit it for every choice of steps. In a coloring \(t^h\)
denotes \(h\) consecutive entries of color \(t\). At modulus three take
\[
 z=(0^a,1^a),\qquad z'=(1^a,0^a),
\]
where the blocks are listed in the order \(B_1,B_2\). Both characters
annihilate the translation part for every choice of \(d_1,d_2\).
Swapping the blocks carries \(z\) to \(z'\). Permutations within the
blocks fix \(z\), so a global shift taking \(z\) to \(z'\) would have
to equal both \(1\) and \(-1\) modulo \(3\). Thus the two characters
lie in different \(\St_{B_1}\times\St_{B_2}\)-orbits within the same
\(\St_{2a}\)-orbit. Corollary~\ref{cor:split-little}(a) fails, so
\(H\) is not proto-Gelfand.

\smallskip
\noindent\emph{Two blocks of unequal size: necessity.}
Put \(|B_1|=a< b=|B_2|\).  If \(d_2=0\), take \(m=2\).  If
\(d_2>1\), take a prime \(p\mid d_2\) and put \(m=p\).  In either
case \(d_2=0\) in \(\mathbb Z/m\mathbb Z\).  Consider
\[
 \begin{array}{c|cc}
       &B_1&B_2\\ \hline
 z     &0^a&1^a0^{\,b-a}\\
 z'    &1^a&0^b .
 \end{array}
\]
Both characters annihilate the translation subgroup: the coloring
on \(B_1\) is constant, and the image of \(d_2Q_{B_2}\) is zero.
They have the same total color multiplicities and therefore lie in
the same \(\St_n\)-orbit.  They cannot be related by
\(\St_{B_1}\times\St_{B_2}\) and a global shift, because a global
shift preserves the property of being constant on \(B_2\), while
\(z|_{B_2}\) is mixed and \(z'|_{B_2}\) is constant.  Again
Corollary~\ref{cor:split-little}(a) fails.  Thus \(d_2=1\) is necessary.

\smallskip
\noindent\emph{Two blocks of unequal size: sufficiency.}
Assume \(a<b\) and \(d_2=1\), and fix \(m\geq1\).  Let \(C_m\) be
the image of \(d_1Q_{B_1}\oplus Q_{B_2}\) in \(A_{n,m}\).
By Lemma~\ref{lem:colors}, every \(\theta\in C_m^\perp\) has a
representative which is constant on \(B_2\).  After a global shift
we may write it as
\[
 z=(u_1,\ldots,u_a,0^b).
 \tag{\(\ddagger\)}\label{eq:normalized-color}
\]
The condition arising from \(d_1Q_{B_1}\) only restricts which
tuples \(u\) occur.

In \eqref{eq:normalized-color}, color \(0\) occurs at least \(b\)
times and every other color occurs at most \(a<b\) times.  Hence
\(0\) is the unique color with multiplicity at least \(b\).
Suppose two normalized elements of \(C_m^\perp\) belong to the same
\(\St_n\)-orbit in the character group.  A permutation followed by
a global color shift takes one representative to the other.  Since
zero is the unique most frequent color, that shift is zero.  The
multisets of colors on \(B_1\) are then equal, while both restrictions
to \(B_2\) are \(0^b\).  The two characters are already in the same
\(\St_{B_1}\times\St_{B_2}\)-orbit.  This proves
Corollary~\ref{cor:split-little}(a).

For condition (b), let \(c_t\) be the number of entries of \(u\) of
color \(t\).  If a permutation stabilizes the character class of
\(z\), it takes \(z\) to \(z+s\) for some global shift \(s\).
Again zero is the unique most frequent color, so \(s=0\).  Therefore
\[
 (\St_n)_\theta\cong
 \St_{b+c_0}\times\prod_{t\neq0}\St_{c_t},
\]
whereas
\[
 P_\theta\cong
 (\St_b\times\St_{c_0})\times
 \prod_{t\neq0}\St_{c_t}.
\]
The pair
\((\St_{b+c_0},\St_b\times\St_{c_0})\) is multiplicity-free by
\eqref{eq:pieri-prelim}, and the remaining direct factors agree.  Hence
\(((\St_n)_\theta,P_\theta)\) is a Gelfand pair.  Corollary~\ref{cor:split-little}(b) holds, so \((G_{n,m},H_m)\) is Gelfand for
every \(m\).  Proposition~\ref{prop:congruence} completes the proof.
\end{proof}

Table~\ref{tab:reflection-classification} gives the criterion in the
positive cases and a detecting modulus in each negative case. For two
blocks of sizes \(a<b\), write \(d_b\) for the step of the larger block.
\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}llll@{}}
\toprule
Blocks & Steps & Proto-Gelfand & Proof or detecting modulus\\
\midrule
One & arbitrary & yes & one-block pair \eqref{eq:complex-reflection-gelfand}\\
Two, \(a<b\) & \(d_b=1\) & yes & unique majority color and Pieri\\
Two, equal sizes & arbitrary & no & \(m=3\)\\
Two, \(a<b\) & \(d_b=0\) & no & \(m=2\)\\
Two, \(a<b\) & \(d_b>1\) & no & any prime \(m\mid d_b\)\\
Three or more & arbitrary & no & \(m=1\)\\
\bottomrule
\end{tabular}
\caption{The reflection-subgroup classification of Theorem~\ref{thm:classification}.}
\label{tab:reflection-classification}
\end{table}

\begin{example}[A scaled one-block subgroup]
The subgroup
\[
 2Q_4\rtimes\St_4\leq\AffSt_4
\]
is proto-Gelfand.  Indeed it is a one-block reflection subgroup, so in
every modulus \(m\) its permutation representation reduces to the
Gelfand pair \((G(\gcd(2,m),\gcd(2,m),4),\St_4)\) from
\eqref{eq:complex-reflection-gelfand}. For odd \(m\), the image of
\(2Q_4\) is the entire translation group \(Q_4/mQ_4\), so the coset
action is trivial.
\end{example}

\begin{example}[The asymmetric two-block boundary]
Take blocks of sizes \(2\) and \(3\) in \(\AffSt_5\). With steps
\((0,1)\), the subgroup is \(\St_2\times\AffSt_3\).
At modulus three, the coloring \((0,1\mid 0,0,0)\) has four zeros.
Its stabilizer in \(\St_5\) is \(\St_4\), and the block stabilizer
of the coloring is \(\St_3\). The corresponding packet is
\(\Ind_{\St_3}^{\St_4}\mathbf1=S^{(4)}\oplus S^{(3,1)}\).
All other packets are multiplicity-free by Theorem~\ref{thm:classification}.

With steps \((0,2)\), reduction modulo two kills all translations.
The colorings \((0,0\mid 1,1,0)\) and \((1,1\mid 0,0,0)\) are
\(\St_5\)-conjugate. Only the second is constant on the larger block,
so they give distinct block orbits even modulo global shifts. The
trivial character of the stabilizer occurs at least twice in this packet.
\end{example}

\begin{corollary}[Mixed and scaled components]\label{cor:mixed}
For \(1\leq a<b\) and every \(d\geq0\),
\[
 \bigl(dQ_a\rtimes\St_a\bigr)
 \times
 \bigl(Q_b\rtimes\St_b\bigr)
 \leq\AffSt_{a+b}
\]
is proto-Gelfand.  In particular,
\[
 \St_a\times\AffSt_b\leq\AffSt_{a+b}
\]
is proto-Gelfand.
\end{corollary}

\section{Finite covers: normal forms and an effective criterion}
\label{sec:allcovers}

The normal form in Section~\ref{sec:cover-normal-form} describes a finite
cover by its translation lattice, its Weyl image and a cocycle
recording the translation parts of its lifts. The existence proof in
Section~\ref{sec:extensions} uses the resulting bounds on the lattice
and the Weyl image. To find the minimum index,
Section~\ref{sec:cover-indices} combines the index formula from the
normal form with the test in Section~\ref{sec:cover-test} for deciding
which covers are proto-Gelfand.

\subsection{A normal form for finite covers}\label{sec:cover-normal-form}

Put a reflection subgroup in the normal form
\[
 H=H(\mathcal B,\mathbf d)=D\rtimes P,
 \qquad
 D=\bigoplus_{B\in\mathcal B}d_BQ_B,
 \qquad
 P=\prod_{B\in\mathcal B}\St_B .
\]
Let
\[
 \mathcal B_+=\{B\in\mathcal B:d_B>0\},
 \qquad
 U=D\otimes_{\mathbb Z}\mathbb Q
   =\bigoplus_{B\in\mathcal B_+}\mathbb Q Q_B
\]
and let
\[
 C=Q_n\cap U=\bigoplus_{B\in\mathcal B_+}Q_B .
\]
Thus \(C\) is the saturation of the translation lattice of \(H\).
Let
\[
 Z=[n]\setminus\bigcup_{B\in\mathcal B_+}B .
\]
If \(c_s^+\) denotes the number of positive-step blocks \(B\in\mathcal B_+\)
of size \(s\), then the setwise stabilizer of \(U\) in \(\St_n\) is
\begin{equation}\label{eq:NU}
 N(U)\cong
 \left(\prod_{s\geq2}\St_s\wr\St_{c_s^+}\right)\times\St_Z.
\end{equation}
The factor \(\St_Z\) acts on all remaining coordinates, independently
of their partition into zero-step blocks.

\begin{theorem}[Lattice--cocycle normal form for finite covers]
\label{thm:cover-normalform}
Let \(K\) be a subgroup with
\[
 H\leq K\leq\AffSt_n,\qquad [K:H]<\infty .
\]
Then \(K\) determines the following data:
\begin{enumerate}[label=\textup{(\roman*)}]
 \item a subgroup \(P\leq L\leq N(U)\);
 \item an \(L\)-stable lattice \(D\leq T\leq C\) with \([T:D]<\infty\);
 \item a \(1\)-cocycle
       \[
       \beta\in Z^1(L,Q_n/T)
       \]
       whose restriction to \(P\) is zero.
\end{enumerate}
Moreover
\begin{equation}\label{eq:cover-data}
 K=K(T,L,\beta)
 =
 \{(q,w)\in Q_n\rtimes L:q+T=\beta(w)\}.
\end{equation}
Conversely, every triple \((T,L,\beta)\) satisfying
\textup{(i)--(iii)} defines a finite cover of \(H\), and
\[
 [K(T,L,\beta):H]=[T:D]\,[L:P].
\]
Thus \eqref{eq:cover-data} also includes covers for which some
permutation lifts have nonzero translation cosets in \(Q_n/T\).
\end{theorem}

\begin{proof}
Let \(T=K\cap Q_n\) and let \(L\) be the image of \(K\) in \(\St_n\).
Since \(H\leq K\), we have \(D\leq T\) and \(P\leq L\).  The index
assumption gives \([T:D]<\infty\), hence
\[
 T\otimes_{\mathbb Z}\mathbb Q
 =
 D\otimes_{\mathbb Z}\mathbb Q=U.
\]
As \(T\subseteq Q_n\), this implies \(T\leq Q_n\cap U=C\).  The
subgroup \(T\) is normal in \(K\), so \(L\) stabilizes \(T\), hence
also \(U\). This gives \(L\leq N(U)\). For \(i\ne j\), the root
\(e_i-e_j\) lies in \(U\) exactly when \(i\) and \(j\) belong to the
same positive-step block. Thus \(U\) determines these blocks and their
complement \(Z\). Its stabilizer permutes blocks of equal size, allows all
coordinate permutations within them and on \(Z\), and has
the form \eqref{eq:NU}.

For \(w\in L\), all elements of \(K\) which project to \(w\) have
translation parts in one coset of \(T\).  Denote this coset by
\(\beta(w)\).  Multiplication in \(Q_n\rtimes L\) gives
\[
 \beta(uv)=\beta(u)+u\beta(v),
\]
so \(\beta\) is a \(1\)-cocycle.  Since \((0,p)\in H\leq K\) for
every \(p\in P\), one has \(\beta(p)=0\).  This proves
\eqref{eq:cover-data}.

Conversely, the cocycle identity makes the right-hand side of
\eqref{eq:cover-data} a subgroup.  It contains \(D\rtimes P\), its
translation subgroup is \(T\), and its image in \(\St_n\) is \(L\).
Counting cosets first in the translation direction and then in the
finite Weyl quotient gives the index formula.
\end{proof}

For example, let the blocks be \(\{1,2\}\) and \(\{3,4\}\), both of
step two. Write \(\alpha=e_1-e_2\), \(\alpha'=e_3-e_4\), and
\(C=\mathbb Z\alpha\oplus\mathbb Z\alpha'\). Here
\(H=2C\rtimes P\) with \(P=\St_2\times\St_2\). The group
\(L=\St_2\wr\St_2\) fixes \(\alpha+\alpha'\) modulo \(2C\), so it
preserves the lattice \(T=2C+\mathbb Z(\alpha+\alpha')\). With zero
cocycle the resulting cover has index
\([T:2C][L:P]=2\cdot2=4\).

\begin{remark}\label{rem:nonsplit}
In \(\AffSt_2\), write \(Q_2=\mathbb Z\alpha\) and let \(s\alpha=-\alpha\).
The subgroup generated by \((\alpha,s)\) has order two and covers
the trivial subgroup.  It has \(T=0\) and \(\beta(s)=\alpha\).
Conjugation by an integral translation changes \(\beta(s)\) by an
element of \(2Q_2\), so this cover and \(\langle(0,s)\rangle\)
are distinct up to integral translation.  The extended translation
\(-\alpha/2\in P_2\) conjugates one to the other.
\end{remark}

\subsection{An effective criterion for a given cover}\label{sec:cover-test}

Fix a finite cover \(K=K(T,L,\beta)\) as in
Theorem~\ref{thm:cover-normalform}. We compare the Mackey packets
of Proposition~\ref{prop:affine-little} across all congruence quotients
of this cover.

Let \(\mu_\infty\) be the group of all complex roots of unity, and let
\[
 \widehat Q_{n,\mathrm{tor}}
 =
 \Hom(Q_n,\mu_\infty)
\]
be the finite-order character group of \(Q_n\), and for a cover datum
\((T,L,\beta)\) put
\[
 \mathcal X_T
 =
 \{\theta\in\widehat Q_{n,\mathrm{tor}}:\theta|_T=1\}.
\]
For \(\theta\in\mathcal X_T\), set
\[
 L_\theta=L\cap(\St_n)_\theta,
 \qquad
 \lambda_\theta(w)=\theta(\beta(w))
 \quad(w\in L_\theta).
\]
The value is well defined because \(\theta\) is trivial on \(T\), and
the cocycle identity shows that \(\lambda_\theta\) is a linear
character of \(L_\theta\).

Fix an \(\St_n\)-orbit
\(\mathcal O\subseteq\widehat Q_{n,\mathrm{tor}}\) meeting
\(\mathcal X_T\).  Choose \(\theta_0\in\mathcal O\), choose
\(\eta_1,\ldots,\eta_r\) representing the \(L\)-orbits in
\(\mathcal O\cap\mathcal X_T\), and choose \(x_i\in\St_n\) with
\(\eta_i=x_i\theta_0\).  Set
\[
 J_i=x_i^{-1}L_{\eta_i}x_i
 \leq(\St_n)_{\theta_0}
\]
and transport \(\lambda_{\eta_i}\) to a character \(\lambda_i\) of
\(J_i\).  Define
\begin{equation}\label{eq:infinite-packet}
 \Xi_{\mathcal O}(T,L,\beta)
 =
 \sum_{i=1}^{r}
 \Ind_{J_i}^{(\St_n)_{\theta_0}}\lambda_i^{-1}.
\end{equation}
Two packets have the same \emph{type} if conjugation by an element of
\(\St_n\) identifies their ambient stabilizers and carries the
character of one packet to that of the other.

\begin{lemma}[Finite realization of packet types]
\label{lem:finite-packets}
Fix cover data \((T,L,\beta)\).  As
\(\theta\in\mathcal X_T\) varies, only finitely many Mackey packet
characters \(\Xi_{\St_n\theta}(T,L,\beta)\) occur, up to conjugacy of
the ambient stabilizer in \(\St_n\).  The occurring packet types are
effectively decidable from an integer basis of \(T\) and
representatives in \(Q_n\) for the finitely many values
\(\beta(w)\), \(w\in L\).  In particular, one can effectively find a
positive integer \(M\) such that every occurring packet type is
realized by a character of order dividing \(M\).
\end{lemma}

\begin{proof}
To determine the packet of \(\theta\), first record its stabilizer
\((\St_n)_\theta\) and those \(x\in\St_n\) for which
\(x\theta\in\mathcal X_T\). Record the \(L\)-orbits of these
characters. For each such \(x\), record the stabilizer
\(L_{x\theta}\) and its linear character
\[
 w\longmapsto(x\theta)(\beta(w))
 \qquad(w\in L_{x\theta}).
\]
Since \(x\theta\) is trivial on \(T\), it has a well-defined
value on the coset \(\beta(w)\in Q_n/T\).
The groups \(\St_n\) and \(L\) are finite, and each stabilizer has
only finitely many linear characters. Hence there are finitely many
choices for these data, each of which determines a packet by
\eqref{eq:infinite-packet} when it is realized.

Choose a basis of the free abelian group \(Q_n\), a basis of \(T\),
and representatives \(b_w\in Q_n\) of \(\beta(w)\), \(w\in L\).
Fix a candidate choice of the orbit, stabilizer and linear-character
data listed above. A character \(\theta\) realizes these data precisely
when it satisfies a finite Boolean combination of conditions of the form
\begin{equation}\label{eq:packet-congruences}
 \theta(q)=\zeta
 \quad\text{or}\quad
 \theta(q)\ne\zeta,
 \qquad q\in Q_n,
\end{equation}
where \(\zeta\) is a root of unity.  For example,
\(x\theta\in\mathcal X_T\) says that \(\theta(x^{-1}t)=1\) on a
basis of \(T\), and \(x\theta=y\theta\) says that
\(\theta(x^{-1}q-y^{-1}q)=1\) on a basis of \(Q_n\). For
\(x\theta\in\mathcal X_T\) and \(w\in L_{x\theta}\), prescribing
\(\lambda_{x\theta}(w)\) amounts to prescribing
\(\theta(x^{-1}b_w)\). Its order divides the order of \(w\) because
\(\lambda_{x\theta}\) is a character of \(L_{x\theta}\).
Taking negations and finite disjunctions
therefore also determines the exact stabilizers and orbit relations.
Expand the resulting conditions into finitely many conjunctive branches.

Identify \(\mathbb Q/\mathbb Z\) with \(\mu_\infty\) by
\(t\mapsto\exp(2\pi i t)\). Fix one conjunctive branch and apply
Smith normal form to the integer matrix of its equalities.  The equality solution set is computed effectively as a
finite disjoint union of sets
\[
 a_f+(\mathbb Q/\mathbb Z)^r,
\]
where the finitely many choices of \(f\) record the finite torsion
coordinates. Fix one component. If a forbidden equality holds
throughout it, discard the component. Remove every forbidden
equality that holds nowhere on it. Each remaining forbidden equality
cuts out a proper affine fiber of a nonzero homomorphism
\((\mathbb Q/\mathbb Z)^r\to\mathbb Q/\mathbb Z\).

If \(r=0\), the remaining component is finite and all inequations are
checked directly.  Suppose \(r>0\), and let \(N\) be the number of
remaining proper affine fibers.  Choose a prime \(p>N\) such that, for
each defining nonzero integer row, at least one coefficient remains
nonzero modulo \(p\).  On the free \(p\)-torsion subgroup
\((\tfrac1p\mathbb Z/\mathbb Z)^r\cong(\mathbb F_p)^r\), every
forbidden fiber is then either empty or a proper affine hyperplane,
containing at most \(p^{r-1}\) points.  Their union contains fewer than
\(p^r\) points, so a \(p\)-torsion point avoids all of them.  Adding
the finite-order translate \(a_f\) gives a finite-order solution of
the complete branch.

For each realizable choice of data, compute the packet by
\eqref{eq:infinite-packet}. Retain one finite-order character of
\(Q_n\) realizing each packet type and let \(M\) be the least common
multiple of the orders of the retained characters. Each of these
characters then factors through \(Q_n/MQ_n\).
\end{proof}

\begin{theorem}[Finite-cover criterion]
\label{thm:general-cover-criterion}
Let \(K=K(T,L,\beta)\) be an arbitrary finite cover of
\(H(\mathcal B,\mathbf d)\).  Then the following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
 \item \(K\) is proto-Gelfand in \(\AffSt_n\);
 \item for every \(\St_n\)-orbit
       \(\mathcal O\subseteq\widehat Q_{n,\mathrm{tor}}\) meeting
       \(\mathcal X_T\), the character
       \(\Xi_{\mathcal O}(T,L,\beta)\) in
       \eqref{eq:infinite-packet} is multiplicity-free.
\end{enumerate}
From \(L\), an integer basis of \(T\), and representatives of
\(\beta(w)\) for \(w\in L\), one can compute the finite list of
occurring packets up to conjugacy of their ambient stabilizers.
One can also compute a single integer \(M=M(T,L,\beta)\) for which
every packet on this list is realized in \(Q_n/MQ_n\).  In particular,
\begin{equation}\label{eq:single-modulus}
 K\text{ is proto-Gelfand}
 \quad\Longleftrightarrow\quad
 (G_{n,M},K_M)\text{ is a Gelfand pair},
\end{equation}
where \(K_M\) denotes the image of \(K\) in \(G_{n,M}\).
\end{theorem}

\begin{proof}
Let \(\theta\in\widehat Q_{n,\mathrm{tor}}\) have order dividing
\(m\).  Then \(\theta\) factors through \(Q_n/mQ_n\).  It annihilates
the image of \(T\) in this quotient exactly when
\(\theta\in\mathcal X_T\), and the reduction of the cocycle
\(\beta\) gives precisely the affine cocycle of \(K_m\) over its
Weyl image \(L\).  Proposition~\ref{prop:affine-little}
therefore says that the multiplicities in
\(\mathbb C[G_{n,m}/K_m]\) are the multiplicities occurring in the
packets \eqref{eq:infinite-packet} for characters of order dividing
\(m\).  Proposition~\ref{prop:congruence} now gives the equivalence
of \textup{(i)} and \textup{(ii)}.

By Lemma~\ref{lem:finite-packets}, choose \(M\) divisible by
the order of a realizing character for every packet type which can
occur.  All those representatives factor through \(Q_n/MQ_n\).
Therefore \((G_{n,M},K_M)\) is Gelfand if and only if every occurring
packet is multiplicity-free.  This proves \eqref{eq:single-modulus}
and the asserted effectivity.
\end{proof}

\begin{corollary}[Single congruence test for split virtually abelian groups]
\label{cor:virtually-abelian}
Let \(\Lambda\cong\mathbb Z^r\), let a finite group \(F\) act on
\(\Lambda\) by integral automorphisms, and put
\(\Gamma=\Lambda\rtimes F\).  Given a finite generating set for a
subgroup \(K\leq\Gamma\), the multiplication table of \(F\), and the
integral matrices describing the action of \(F\) on \(\Lambda\),
there is an effectively computable integer \(M\geq1\) such that
\[
 (\Gamma,K)\text{ is proto-Gelfand}
 \quad\Longleftrightarrow\quad
 \bigl((\Lambda/M\Lambda)\rtimes F,K_M\bigr)
 \text{ is a Gelfand pair},
\]
where \(K_M\) is the image of \(K\) in \((\Lambda/M\Lambda)\rtimes F\).
\end{corollary}

\begin{proof}
Set \(T=K\cap\Lambda\), let \(L\) be the image of \(K\) in \(F\),
and let \(\beta:L\to\Lambda/T\) be the cocycle defined by the cosets
of translation parts.  These data are effectively obtainable from the
stated input.  The projected generators determine the finite subgroup
\(L\leq F\).  Choose a Schreier transversal for the map \(K\to L\);
the corresponding Schreier generators of its kernel lie in \(\Lambda\)
and generate \(T\).  Smith normal form then gives an
integer basis of \(T\), while the translation parts of the chosen
transversal give representatives for the values of \(\beta\).
Every finite image of \(\Gamma\) factors
through \((\Lambda/m\Lambda)\rtimes F\) for some \(m\).  The affine
little-group formula, the finite packet-type argument and the
Smith-normal-form realization proof above use only that \(\Lambda\)
is a finitely generated free abelian group and \(F\) is finite.  They
therefore apply to \((\Lambda,F,T,L,\beta)\). For each packet type,
choose a finite-order character of \(\Lambda\) realizing it. The least
common multiple of the orders of these characters is a valid modulus
\(M\).
\end{proof}

Corollary~\ref{cor:virtually-abelian} applies to every affine Weyl group
\(Q^\vee\rtimes W_0\), where \(Q^\vee\) is the coroot lattice and
\(W_0\) is the finite Weyl group~\cite[Chapter~4]{Humphreys}.
Even in type \(\widetilde A_2\), the modulus
must depend on the subgroup.  Given any prescribed \(M\geq1\), take a
prime \(p\nmid M\) and set \(B=\{2,3\}\).  The two subgroups
\[
 H_p=pQ_B\rtimes\St_B,\qquad H_1=Q_B\rtimes\St_B
 \quad\text{of }\AffSt_3
\]
have the same image modulo \(M\), since multiplication by \(p\) is
bijective on \(Q_B/MQ_B\).  Theorem~\ref{thm:classification} shows that
\(H_1\) is proto-Gelfand.  Modulo \(p\), the translation part of
\(H_p\) vanishes, and the colors \((1,0,0)\) and \((0,1,0)\)
give two \(\St_B\)-orbits in the same \(\St_3\)-orbit even after
global shifts, since only the first is constant on \(B\).  Thus \(H_p\)
fails the test at \(p\).

\begin{corollary}[Finite covers with zero cocycle]\label{cor:all-split-covers}
Suppose \(\beta=0\), so \(K=T\rtimes L\).  Then \(K\) is
proto-Gelfand if and only if both of the following hold:
\begin{enumerate}[label=\textup{(\alph*)}]
 \item every \(\St_n\)-orbit in
       \(\widehat Q_{n,\mathrm{tor}}\) meets \(\mathcal X_T\) in at
       most one \(L\)-orbit;
 \item for every \(\theta\in\mathcal X_T\), the finite pair
       \[
       ((\St_n)_\theta,L_\theta)
       \]
       is a Gelfand pair.
\end{enumerate}
Both conditions admit a finite effective test by
Lemma~\ref{lem:finite-packets}.
\end{corollary}

\begin{proof}
All stabilizer characters \(\lambda_\theta\) are trivial.  Therefore
Theorem~\ref{thm:general-cover-criterion} and
Corollary~\ref{cor:split-little} give exactly \textup{(a)} and
\textup{(b)}.
\end{proof}

\begin{example}[A nonsplit cover]\label{ex:twisted-cover}
Partition \([6]\) into three consecutive pairs and write
\(\alpha_i=e_{2i-1}-e_{2i}\), \(C=\bigoplus_{i=1}^3\mathbb Z\alpha_i\).
Take \(T=2C\), \(P=\St_2^3\), \(L=\St_2\wr\St_3\), and
\(H=T\rtimes P\).  Put \(\gamma=\alpha_1+\alpha_2+\alpha_3\) and let
\(\epsilon:L\to\mathbb Z/2\mathbb Z\) be the sign of the permutation
of the three blocks.  The class \(\gamma+T\) is \(L\)-fixed of order
two, so \(\beta(w)=\epsilon(w)\gamma+T\) defines a cocycle that
vanishes on \(P\).  The resulting cover \(K=K(T,L,\beta)\) has index
\([K:H]=6\).

Let \(r=(35)(46)\).  Every lift of \(r\) has first-block translation
\((1+2k)\alpha_1\) for some integer \(k\).  Since \(r\) fixes the
first block pointwise, the square of every lift has nonzero
translation there.  Thus the projection \(K\to L\) has no
group-theoretic section.

Modulo \(2\), the image of \(T\) vanishes. Binary colorings with
exactly two entries equal to \(1\) represent a single \(\St_6\)-orbit
of characters. It contains two \(L\)-orbits with representatives
\[
 (0,0,0,0,1,1),\qquad (0,0,0,1,0,1).
\]
The first coloring splits no pair and the second splits two.
Both characters take value \(1\) on \(\gamma\).  Hence both
stabilizer characters are trivial, and each summand of
\eqref{eq:infinite-packet} contributes one copy of the trivial
character of \(\St_4\times\St_2\).  It follows that
\((G_{6,2},K_2)\) is not Gelfand.
\end{example}

\begin{example}[A single modulus realizing all packets]
In Remark~\ref{rem:nonsplit}, take \(H=1\) and
\(K=\langle(\alpha,s)\rangle\le\AffSt_2\). Here \(T=0\),
\(L=\langle s\rangle\), and \(\beta(s)=\alpha\). A finite-order
character of \(Q_2\) is determined by the root of unity
\(z=\theta(\alpha)\), and \(s\) acts by \(z\mapsto z^{-1}\).
Each orbit contributes one summand. For \(z=\pm1\) the stabilizer is
\(L\), and its character takes \(s\) to \(z\). The remaining orbits
have trivial stabilizer. Table~\ref{tab:rank-one-packets} lists the
three packets, all of which are multiplicity-free. Thus \(K\) is
proto-Gelfand. Four is the least modulus realizing all three types,
since modulus two has no orbit with trivial stabilizer and odd moduli
omit \(-1\).
\begin{table}[htbp]
\centering
\caption{Packets for the rank-one cover \(\langle(\alpha,s)\rangle\).
The last column gives a representative at modulus four.}
\label{tab:rank-one-packets}
\begin{tabular}{@{}llll@{}}
\toprule
Orbit of \(z\) & Stabilizer & Packet character & Representative\\
\midrule
\(\{1\}\) & \(L\) & trivial & \(1\)\\
\(\{-1\}\) & \(L\) & sign & \(-1\)\\
\(\{z,z^{-1}\}\), \(z\ne\pm1\) & \(\{1\}\) & trivial & \(\mathrm i\)\\
\bottomrule
\end{tabular}
\end{table}
\end{example}

\section{Block normalizers and the existence of finite covers}
\label{sec:extensions}

We first treat reflection subgroups for which every nonsingleton block
has step one. We call them \emph{full-component} subgroups. The
translation lattice of such a subgroup is saturated, so every finite
cover of the subgroup has the same translation lattice. In block-sum
coordinates, an extended translation then removes the cocycle of the
cover. We use saturation to decide whether an arbitrary
reflection subgroup admits a proto-Gelfand finite cover.

\subsection{Covers of full-component subgroups}

For a set partition \(\mathcal B\) of \([n]\), put
\[
 C_{\mathcal B}=\bigoplus_{B\in\mathcal B}Q_B,
 \qquad
 P_{\mathcal B}=\prod_{B\in\mathcal B}\St_B,
 \qquad
 H_{\mathcal B}=C_{\mathcal B}\rtimes P_{\mathcal B}.
\]
If \(c_s\) denotes the number of blocks of size \(s\), the block normalizer
\(N_{\mathcal B}\) and the \emph{canonical cover} \(K_{\mathcal B}\)
are given by
\[
 N_{\mathcal B}:=N_{\St_n}(P_{\mathcal B})
 \cong\prod_s(\St_s\wr\St_{c_s}),
 \qquad
 K_{\mathcal B}:=C_{\mathcal B}\rtimes N_{\mathcal B}.
\]
A cyclic group of color shifts acts on both members of the stabilizer
pairs below.

\begin{lemma}[Common permutation extension]\label{lem:cyclic-extension}
Let a finite group \(D\) act on \(\prod_t G_t\) by automorphisms
permuting the factors and carrying each \(K_t\le G_t\) to the
corresponding subgroup of its image factor. If every \((G_t,K_t)\)
is a finite Gelfand pair, then
\[
 \left(\left(\prod_tG_t\right)\rtimes D,
       \left(\prod_tK_t\right)\rtimes D\right)
\]
is a Gelfand pair.
\end{lemma}

\begin{proof}
Put \(N=\prod_tG_t\) and \(H_0=\prod_tK_t\).  If
\(G=N\rtimes D\) and \(H=H_0\rtimes D\), then \(G=NH\) and
\(N\cap H=H_0\).  Hence, as an \(N\)-set,
\[
 G/H\cong N/H_0.
\]
Therefore
\[
 \Res_N^G\mathbb C[G/H]
 \cong
 \mathbb C[N/H_0]
 \cong
 \bigotimes_t\mathbb C[G_t/K_t].
\]
Each factor is multiplicity-free, and irreducible representations of
the direct product \(N\) are external tensor products of irreducibles
of the factors; consequently the displayed \(N\)-module is
multiplicity-free.

Finally, if a finite-dimensional semisimple \(G\)-module contained an
irreducible \(G\)-module with multiplicity at least two, then after
restriction to the normal subgroup \(N\) every irreducible
constituent of that module would occur with multiplicity at least two.
This contradicts multiplicity-freeness of the restriction.  Thus
\(\mathbb C[G/H]\) is multiplicity-free as a \(G\)-module.
\end{proof}

We apply the block-sum map to the cocycle of a finite cover.

\begin{proposition}[Splitting of finite covers]\label{prop:cover-splitting}
Let \(K\) be a finite cover of \(H_{\mathcal B}\).  Then there exist
\(c\in P_n\) and a group
\[
 P_{\mathcal B}\leq L\leq N_{\mathcal B}
\]
such that
\[
 \alpha_c(K)=C_{\mathcal B}\rtimes L.
\]
In particular, finite covers of a full-component reflection subgroup
are, up to an automorphism induced by an extended affine translation,
split finite Weyl covers.
\end{proposition}

\begin{proof}
The block-sum map identifies
\[
 Q_n/C_{\mathcal B}
 \cong
 M_{\mathcal B}:=
 \left\{(r_B)_{B\in\mathcal B}\in\mathbb Z^{\mathcal B}:
              \sum_Br_B=0\right\}.
\]
Thus \(C_{\mathcal B}\) is saturated in \(Q_n\). Since
\(K\cap Q_n\) contains \(C_{\mathcal B}\) with finite index,
\(K\cap Q_n=C_{\mathcal B}\). The image \(L\) of \(K\) in \(\St_n\)
preserves this lattice and hence its partition: for \(i\ne j\),
\(e_i-e_j\in C_{\mathcal B}\) exactly when \(i,j\) lie in the same
block. Therefore \(P_{\mathcal B}\le L\le N_{\mathcal B}\).

Modulo \(C_{\mathcal B}\), the subgroup \(K\) is the graph of a
1-cocycle \(\beta:L\to M_{\mathcal B}\).  Because
\(H_{\mathcal B}\leq K\), the cocycle vanishes on
\(P_{\mathcal B}\).  This subgroup acts trivially on the block-sum
quotient \(M_{\mathcal B}\), so \(\beta\) descends to a cocycle on
\(R=L/P_{\mathcal B}\), which acts by permuting blocks of equal size.
By \eqref{eq:permutation-shapiro}, the cocycle in the permutation
lattice \(\mathbb Z^{\mathcal B}\) obtained from \(\beta\) is a
coboundary. Hence there is a vector \(v\in\mathbb Z^{\mathcal B}\)
such that
\begin{equation}\label{eq:block-coboundary}
 \beta(r)=rv-v\qquad(r\in R).
\end{equation}

Choose \(z\in\mathbb Z^n\) whose sum on the block \(B\) is \(v_B\),
and put
\[
 k=\sum_{B\in\mathcal B}v_B=\sum_{i=1}^nz_i,
 \qquad
 c=z-\frac{k}{n}(1,\ldots,1)\in P_n.
\]
Let \(S:Q_n\to M_{\mathcal B}\) be the block-sum map.  Since
\(c\in P_n\), one has \(c-lc\in Q_n\) for every \(l\in L\), so the
following block-sum calculation is legitimate.  If \(l\in L\) has
image \(r\in R\), then \(r\) permutes only blocks of equal size.  The correction vector with block sums
\((|B|k/n)_B\) is therefore \(R\)-fixed, and hence
\[
 S(c-lc)=v-rv=-\beta(r)
\]
by \eqref{eq:block-coboundary}.  Thus
\(c-lc\equiv-\beta(l)\pmod{C_{\mathcal B}}\).  It follows directly that
applying \(\alpha_c\) to the graph of \(\beta\) makes its cocycle zero,
so
\[
 \alpha_c(K)=C_{\mathcal B}\rtimes L.
\]
Finally, if \(p\in P_{\mathcal B}\), then \(p\) preserves every block,
so \(S(c-pc)=0\) and hence \(c-pc\in C_{\mathcal B}\).  Therefore
\(\alpha_c(H_{\mathcal B})=H_{\mathcal B}\): the same extended-affine
automorphism which splits \(K\) preserves the reflection subgroup it
covers.
\end{proof}

Call the block-size profile \(\mathbf c=(c_s)_s\)
\emph{subset-sum rigid} if
\begin{equation}\label{eq:ssr}
 (u_s)_s\longmapsto\sum_s s u_s,
 \qquad 0\leq u_s\leq c_s,
\end{equation}
is injective.  For a subprofile \(\mathbf u=(u_s)_s\leq\mathbf c\),
set
\[
 M(\mathbf u)=\sum_s s u_s,
 \qquad
 N(\mathbf u)=\prod_s(\St_s\wr\St_{u_s})
 \leq\St_{M(\mathbf u)},
\]
omitting factors with \(u_s=0\).  We call \(\mathbf c\)
\emph{hereditarily multiplicity-free} if
\((\St_{M(\mathbf u)},N(\mathbf u))\) is a Gelfand pair for every
nonzero subprofile \(\mathbf u\leq\mathbf c\).

\begin{theorem}[Finite-cover classification]\label{thm:cover-classification}
Let \(K\) be a finite cover of \(H_{\mathcal B}\). Then \(K\) is
proto-Gelfand if and only if the block-size profile \(\mathbf c\)
is both subset-sum rigid and hereditarily multiplicity-free, and there exists
\(c\in P_n\) such that
\[
 \alpha_c(K)=K_{\mathcal B}=C_{\mathcal B}\rtimes N_{\mathcal B}.
\]
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:cover-splitting}, we may write
\(K=C_{\mathcal B}\rtimes L\) with \(P_{\mathcal B}\le L\le N_{\mathcal B}\).
Suppose \(L\ne N_{\mathcal B}\) and choose \(w\in N_{\mathcal B}\setminus L\).
At a prime modulus \(p>|\mathcal B|\), give each block a distinct color.
The resulting block-constant coloring represents a character \(\theta\)
annihilating \(C_{\mathcal B}\). Its set of colors is a nonempty proper
subset of \(\mathbb Z/p\mathbb Z\), so the only global shift preserving
the set is zero. It follows that \((\St_n)_\theta=P_{\mathcal B}\).
As \(w\) preserves the partition, \(w\theta\) also annihilates
\(C_{\mathcal B}\). The two characters are in the same
\(\St_n\)-orbit and in different \(L\)-orbits, since
\((\St_n)_\theta=P_{\mathcal B}\le L\). By
Corollary~\ref{cor:split-little}(a), the image of \(K\) at this
modulus fails to be Gelfand. Hence every proto-Gelfand cover has \(L=N_{\mathcal B}\).

Consider the canonical cover \(K_{\mathcal B}\). Fix \(m\ge3\) and
suppose its image modulo \(m\) is a Gelfand subgroup. For each nonempty
proper subprofile \(\mathbf u\), color a collection of blocks of that
profile \(1\) and all remaining blocks \(0\). The number of coordinates
of color \(1\) is \(M(\mathbf u)\). If two different subprofiles had
the same sum, their colorings would be \(\St_n\)-conjugate. Since
\(\{0,1\}\) has no nonzero translation symmetry in \(\mathbb Z/m\mathbb Z\),
an \(N_{\mathcal B}\)-conjugacy of the characters would have to match
the two collections block by block, preserving sizes. Their distinct
subprofiles rule this out, contrary to Corollary~\ref{cor:split-little}(a). The empty and full subprofiles are
the unique ones of sums \(0\) and \(n\), respectively, so
\eqref{eq:ssr} is injective.

For each nonempty proper \(\mathbf u\), its two-color assignment gives the stabilizer pair
\[
 \bigl(\St_M\times\St_{n-M},\,
       N(\mathbf u)\times N(\mathbf c-\mathbf u)\bigr),
 \qquad M=M(\mathbf u),
\]
because every permutation stabilizing the character preserves both
colors. Corollary~\ref{cor:split-little}(b) makes this a Gelfand pair.
Its permutation module is the external tensor product of the two
coset modules. Since the second contains the trivial representation,
a repeated constituent of the first would give a repeated constituent
of the product. Thus the pair for \(\mathbf u\) is Gelfand. For the
full subprofile, the constant coloring gives \((\St_n,N_{\mathcal B})\)
itself. This proves hereditary multiplicity-freeness.

Conversely, assume both profile conditions and take any \(m\ge1\).
Every character annihilating \(C_{\mathcal B}\) is represented by a
block-constant coloring. Let \(u_s(t)\) count the blocks of size \(s\)
and color \(t\), put \(\mathbf u(t)=(u_s(t))_s\), and write
\(M(t)=\sum_s s u_s(t)\) for the number of coordinates of color \(t\).
For two \(\St_n\)-conjugate characters, a global shift aligns all their
numbers \(M(t)\). By \eqref{eq:ssr}, their subprofiles \(\mathbf u(t)\)
then agree for every \(t\). Matching blocks of the same size and color
gives \(N_{\mathcal B}\)-conjugacy, as required by
Corollary~\ref{cor:split-little}(a).

Fix such a character \(\theta\) and let \(D\le\mathbb Z/m\mathbb Z\)
be the group of shifts preserving all \(M(t)\). Rigidity gives
\(\mathbf u(t)=\mathbf u(t+d)\) for each \(d\in D\). For every
size \(s\) and color \(t\), number the blocks with these data, and
number the coordinates in each block. For a generator \(d\) of \(D\),
send the coordinate with labels \((s,t,k,i)\) to that with labels
\((s,t+d,k,i)\). This permutation belongs to \(N_{\mathcal B}\),
has order \(|D|\), and induces the shift \(-d\) on colorings.
It therefore generates a common complement \(\widehat D\cong D\)
to the color-preserving subgroups in the two stabilizers. Explicitly,
\[
 (\St_n)_\theta=
 \left(\prod_t\St_{M(t)}\right)\rtimes\widehat D,\qquad
 (N_{\mathcal B})_\theta=
 \left(\prod_tN(\mathbf u(t))\right)\rtimes\widehat D,
\]
where the products run over the colors that occur. Hereditary
multiplicity-freeness and Lemma~\ref{lem:cyclic-extension} give
Corollary~\ref{cor:split-little}(b). Hence the image of
\(K_{\mathcal B}\) is Gelfand at every modulus, and
Proposition~\ref{prop:congruence} proves the claim.
\end{proof}

\subsection{Admissible profiles and existence of covers}

\begin{example}[Sharpness of the modulus bound]\label{ex:optimal-modulus}
For the profile \((1,1,2)\), put the singleton coordinates first, so
\(N_{\mathcal B}=\St_{\{1,2\}}\times\St_{\{3,4\}}\).
At modulus \(1\) the pair \((\St_4,N_{\mathcal B})\) is Gelfand by
\eqref{eq:pieri-prelim}.

At modulus \(2\), normalize the color on the two-element block to
\(0\). Up to \(N_{\mathcal B}\), the possible colorings are
\(0000\), \(1000\), and \(1100\). Their two color multiplicities,
viewed as an unordered pair, are distinct, so each \(\St_4\)-orbit
meets the annihilator in a single \(N_{\mathcal B}\)-orbit.
The three stabilizer pairs, in the same order, are
\[
 (\St_4,\St_2\times\St_2),\qquad
 (\St_3,\St_2),\qquad
 (\St_2\wr\St_2,\St_2\times\St_2).
\]
The first two are Gelfand by \eqref{eq:pieri-prelim}. In the last
case a permutation may interchange the two color classes since this
amounts to a global shift. The subgroup has index two and the pair
is Gelfand. Corollary~\ref{cor:split-little} now gives the Gelfand
property at modulus \(2\).

At modulus \(3\), the colorings \(1100\) and \(0011\) are
\(\St_4\)-conjugate, both annihilate \(C_{\mathcal B}\), and their
common color set \(\{0,1\}\) has no nonzero translation symmetry.
Since \(N_{\mathcal B}\) preserves the singleton coordinates, the
two characters belong to different \(N_{\mathcal B}\)-orbits.
Corollary~\ref{cor:split-little}(a) fails.

Figure~\ref{fig:two-colorings} shows why the same two colorings
represent the same character at modulus two.
\begin{figure}[htbp]
\centering
\setlength{\fboxsep}{4pt}
\begin{tabular}{@{}c@{\qquad}c@{}}
Color the singletons & Color the two-element block\\[3pt]
\fbox{\(\bullet\)}\,\fbox{\(\bullet\)}\,\fbox{\(\circ\;\circ\)} &
\fbox{\(\circ\)}\,\fbox{\(\circ\)}\,\fbox{\(\bullet\;\bullet\)}
\end{tabular}
\caption{Two colorings of \((1,1,2)\). Each box is a block. Open and
solid circles denote \(0\) and \(1\). Adding \(1\) interchanges these
colors modulo two. Modulo three it sends \(1\) to \(2\).}
\label{fig:two-colorings}
\end{figure}

Direct enumeration of this coset action gives degrees \(6,24,54\)
and respectively \(3,7,12\) orbits on ordered pairs at moduli
\(1,2,3\). The orbital adjacency matrices commute at the first
two moduli and fail to commute at the third. The accompanying
archive \texttt{affine\_A\_cover\_verification.zip} contains the
enumeration (\texttt{verify.py}) and its output (\texttt{results.txt}).
\end{example}

\begin{corollary}[Block profiles and the least uniform test modulus]\label{cor:profile-list}
Fix \(m\ge3\). For the block-normalizer cover \(K_{\mathcal B}\), the
following conditions are equivalent.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(K_{\mathcal B}\) is proto-Gelfand.
\item The profile of \(\mathcal B\) occurs in
      Table~\ref{tab:admissible-profiles}.
\item The image of \(K_{\mathcal B}\) in \(G_{n,m}\) is a Gelfand
      subgroup.
\end{enumerate}
The least positive modulus for which this equivalence holds for all
\(n\ge2\) and all block profiles is \(3\).
\end{corollary}

\begin{proof}
Condition~(a) implies~(c) by definition. The two-color arguments in
the proof of Theorem~\ref{thm:cover-classification} show that~(c)
forces both subset-sum rigidity and hereditary multiplicity-freeness,
so the theorem gives~(a). Example~\ref{ex:optimal-modulus}
shows that neither \(1\) nor \(2\) suffices for all profiles.
It remains to determine which profiles satisfy~(a).

For \(s^c\), the weighted sum \(u\mapsto su\) is injective.
The hereditary condition in Theorem~\ref{thm:cover-classification}
requires \((\St_{su},\St_s\wr\St_u)\) to be Gelfand for
\(1\le u\le c\). The list in \eqref{eq:GM-wreath-list} is closed
under decreasing \(c\), which gives the uniform row of the table.

Let \(o_j\) count the \(N_{\mathcal B}\)-orbits on the \(j\)-subsets
of \([n]\). By \eqref{eq:subset-orbit-difference}, the multiplicity
of \(S^{(n-j,j)}\) in the permutation representation on
\(\St_n/N_{\mathcal B}\) equals \(o_j-o_{j-1}\) for \(1\le j\le n/2\).
The point orbits are the unions of all blocks of each given size.
Thus three distinct sizes give multiplicity at least two for the
standard representation. Suppose there are two sizes and both point orbits have at
least two elements. If one orbit consists of at least two
nonsingleton blocks, there are at least four orbits on pairs. A pair
can lie in one of those blocks, meet two of them, meet both point
orbits, or lie in the other point orbit. Thus \(o_2-o_1\ge2\).
The remaining profiles with both point orbits of size at least two
are \((s,t)\) with \(2\le s<t\) and \((1^c,t)\). The latter is
subset-sum rigid precisely when \(c<t\), since the possible sums
are \(0,\ldots,c\) and \(t,\ldots,t+c\). For \((s,t)\) the four
sums \(0,s,t,s+t\) are distinct. In both families the subprofile
normalizers are full symmetric groups or products of two such
groups on disjoint sets, so \eqref{eq:pieri-prelim} proves the
hereditary condition.

A point orbit of size one leaves a single singleton and \(d\) blocks
of a common size \(t\ge2\). For \(d=1\) the profile is \((1,t)\), already covered above.
For \(d\ge2\), the subprofile sums \(it\) and \(it+1\),
\(0\le i\le d\), are all distinct. If \(t,d\ge3\), a pair
avoiding the singleton has two possible block-intersection patterns,
and a triple avoiding it has three. Including the singleton adds one
pair orbit and two triple orbits. Thus \(o_2=3\) and \(o_3=5\),
and \(S^{(n-3,3)}\) has multiplicity two. If \(t=2\) or \(d=2\),
the full-profile pair is Gelfand by \eqref{eq:fixed-point-wreath-prelim}.
Deleting blocks
leaves one of these families, a uniform profile in the first row, or a
singleton together with one block. This completes the list in
Table~\ref{tab:admissible-profiles} and proves~(a)\(\Leftrightarrow\)(b).
\end{proof}

For example, the profiles \(5^3\) and \(3^5\) on \(15\) coordinates
are both subset-sum rigid. For three blocks of size \(5\), the pairs
\((\St_{5u},\St_5\wr\St_u)\) are Gelfand for \(u=1,2,3\) by
\eqref{eq:GM-wreath-list}, so the canonical cover is proto-Gelfand.
For five blocks of size \(3\), the same list shows that
\(\mathbb C[\St_{15}/(\St_3\wr\St_5)]\) already has a repeated
constituent at modulus one.

\begin{theorem}[Existence of a proto-Gelfand finite cover]
\label{thm:cover-existence}
Let \(H=D\rtimes P\) be a reflection subgroup in the normal form
of Proposition~\ref{prop:normalform}. Form a partition \(\mathcal A\)
by keeping the nonsingleton blocks of positive step and making
each remaining coordinate a singleton. Then \(H\) has a proto-Gelfand
finite cover if and only if the profile of \(\mathcal A\) occurs in
Table~\ref{tab:admissible-profiles}. In that case one such cover is
\[
 K_{\mathcal A}=C_{\mathcal A}\rtimes N_{\mathcal A},
 \qquad
 [K_{\mathcal A}:H]=[C_{\mathcal A}:D]\,[N_{\mathcal A}:P].
\]
Every proto-Gelfand finite cover of \(H\) projects onto
\(N_{\mathcal A}\) in \(\St_n\).
\end{theorem}

\begin{proof}
The saturation of \(D\) in \(Q_n\) is \(C=C_{\mathcal A}\), and
the stabilizer of \(D\otimes_{\mathbb Z}\mathbb Q\) is
\(N_{\mathcal A}\) by \eqref{eq:NU}. The permutations within the
positive-step blocks generate \(P_{\mathcal A}\). Within each
zero-step block, the elements of \(P\) permute singleton blocks of
\(\mathcal A\). Hence \(P_{\mathcal A}\le P\le N_{\mathcal A}\).
Since \([C:D]<\infty\), the group \(K_{\mathcal A}\) contains \(H\)
with the stated index. Corollary~\ref{cor:profile-list} gives
sufficiency.

Conversely, let \(K\) be a proto-Gelfand finite cover of \(H\), with
Weyl image \(L\). Theorem~\ref{thm:cover-normalform} gives
\(L\le N_{\mathcal A}\) and \(K\cap Q_n\le C\). Hence \(K\)
normalizes \(C\), and \((CK)\cap Q_n=C\). The group \(CK\) contains
\(H_{\mathcal A}=C\rtimes P_{\mathcal A}\) with finite index
\([L:P_{\mathcal A}]\). It is proto-Gelfand by
Lemma~\ref{lem:overgroup}. Applying
Theorem~\ref{thm:cover-classification} to this full-component cover
gives the two profile conditions and therefore membership in
Table~\ref{tab:admissible-profiles} by Corollary~\ref{cor:profile-list}. The extended translation used in Theorem~\ref{thm:cover-classification}
preserves the Weyl image of \(CK\), so \(L=N_{\mathcal A}\).
\end{proof}

\begin{example}[The same block sizes with different finite components]
Suppose that the block sizes are \(2\) and \(3\), in that order. For steps
\((0,2)\) the reduced partition has block sizes \((1,1,3)\) and
its normalizer is \(\St_2\times\St_3=P\). Enlarging the translation
lattice from \(2Q_3\) to \(Q_3\) gives a proto-Gelfand cover of
index four. With steps \((2,0)\) the reduced sizes are \((2,1,1,1)\).
Two singletons and the block of size two have the same total size.
Their two-color assignments violate subset-sum rigidity, so the
reflection subgroup admits no proto-Gelfand finite cover.
\end{example}

For the subgroup \(H\) in Example~\ref{ex:twisted-cover},
\(\mathcal A\) has profile \(2^3\). The cover constructed there fails at
modulus two. The group \(C_{\mathcal A}\rtimes(\St_2\wr\St_3)\) is a proto-Gelfand
finite cover of the same \(H\) by Theorem~\ref{thm:cover-existence}.

For the family \(2^c\) the finite wreath-product model gives another
description. At modulus \(m\) a coordinate pair has translation part
\((u,-u)\), so the image of \(K_{\mathcal B}\) is the subgroup in
\eqref{eq:marberg-prelim}. Its permutation character in \(G(m,1,2c)\)
is multiplicity-free. Transitivity of induction then gives the same
conclusion in the intermediate group \(G(m,m,2c)\).

\begin{example}[A cover outside the uniform modulus-three test]
Take \(H=1\) and its finite cover
\(K=\mathfrak A_4\le\St_4\le\AffSt_4\), where \(\mathfrak A_4\) is the
alternating group. Modulo \(3\), every coloring
has a repeated color, so its \(\St_4\)-stabilizer contains an odd
transposition. Each \(\St_4\)-orbit is therefore a single
\(\mathfrak A_4\)-orbit, and the stabilizer inclusions have index two.
Corollary~\ref{cor:split-little} gives a Gelfand pair. Modulo \(5\),
the coloring \((0,1,2,3)\) uses four distinct colors and its support
has no nonzero translation symmetry. Its stabilizer is trivial, so
its \(\St_4\)-orbit splits into two \(\mathfrak A_4\)-orbits.
Thus \(K\) is not proto-Gelfand.
\end{example}

\section{Minimum indices and double covers}\label{sec:cover-indices}

\subsection{The minimum index}

Write \(H=D\rtimes P\) in block form, let \(\mathcal A\) be the
partition in Theorem~\ref{thm:cover-existence}, and put
\(C=C_{\mathcal A}\), \(N=N_{\mathcal A}\). Define
\[
 \mu(H)=\min\{[K:H]: H\le K\le\AffSt_n,\ [K:H]<\infty,\
                       K\text{ is proto-Gelfand}\},
\]
with \(\mu(H)=\infty\) when this set is empty. A double cover means a
cover of index exactly two. An extended-translation automorphism
preserves all cover indices and the proto-Gelfand property, so
computations in block form apply to the original subgroup.

\begin{proposition}[Index of a proto-Gelfand cover]\label{prop:index-bounds}
If the profile of \(\mathcal A\) occurs in
Table~\ref{tab:admissible-profiles}, every proto-Gelfand finite cover
\(K\) has index
\begin{equation}\label{eq:cover-index-necessary}
 [K:H]=[N:P]\,[T:D],\qquad D\le T=K\cap Q_n\le C.
\end{equation}
In particular \([N:P]\) divides \([K:H]\) and
\[
 [N:P]\ \le\ \mu(H)\ \le\ [N:P]\,[C:D].
\]
If \(z\) is the number of coordinates outside the positive-step blocks
and \(c_s^+\) the number of positive-step blocks of size \(s\), the two
factors in the upper bound are
\[
 [N:P]
  =\frac{z!}{\prod_{B:\,d_B=0}|B|!}\prod_{s\ge2}c_s^+!,
 \qquad
 [C:D]=\prod_{B:\,d_B>0}d_B^{\,|B|-1}.
\]
\end{proposition}

\begin{proof}
Theorem~\ref{thm:cover-existence} gives \(L=N\) for the Weyl
image of every such \(K\). The index formula in
Theorem~\ref{thm:cover-normalform} gives \eqref{eq:cover-index-necessary}.
The canonical cover realizes \(T=C\). The group \(N\) permits all
permutations on the \(z\) residual coordinates and permutes positive-step
blocks of each size among themselves. The group \(P\) permits only the
internal permutations of the original blocks. Their orders give the
first factor, and \(\operatorname{rank}Q_B=|B|-1\) gives the second.
\end{proof}

\begin{corollary}[Saturated translation lattices]\label{cor:saturated-cover-index}
Suppose \(D=C\). If the profile of \(\mathcal A\) is admissible, every
proto-Gelfand finite cover of \(H\) has index \([N:P]\), and this
index equals \(\mu(H)\). A proto-Gelfand double cover exists precisely
when the profile is admissible and \([N:P]=2\).
For a full-component subgroup \(H_{\mathcal B}\) with admissible
profile \((c_s)_s\), this specializes to
\[
 \mu(H_{\mathcal B})=\prod_s c_s!.
\]
Thus such a subgroup has a proto-Gelfand double cover exactly when
one block size occurs twice and every other size occurs at most once.
\end{corollary}

\begin{proof}
In \eqref{eq:cover-index-necessary}, \(D=C\) forces \(T=D\).
Theorem~\ref{thm:cover-existence} gives existence exactly for the
admissible profiles. In the full-component case,
\(N_{\mathcal B}/P_{\mathcal B}\cong\prod_s\St_{c_s}\), whose order
is two precisely under the stated repetition condition.
\end{proof}

Put \(Q=Q_n\) and \(q=[N:P]\). We classify covers of this fixed \(H\) up to conjugation by integral
translations preserving \(H\). Their translation vectors form the lattice
\[
 U_H=\{z\in Q:z-pz\in D\text{ for every }p\in P\}.
\]
These conjugations preserve the index and the proto-Gelfand property.

\begin{theorem}[Minimum index]\label{thm:minimum-cover-index}
If the profile of \(\mathcal A\) is absent from
Table~\ref{tab:admissible-profiles}, then \(\mu(H)=\infty\).
Otherwise let \(T\) range over the \(N\)-stable lattices with
\(D\leq T\leq C\), set \(A_T=Q/T\), and put
\[
 Z_T=\{\beta\in Z^1(N,A_T):\beta|_P=0\},\qquad
 F_T=Z_T/\{\delta_z:z\in U_H\},\qquad
 \delta_z(w)=z-wz+T.
\]
Every \(F_T\) is finite and effectively computable. Let \(E_T\) be the
subset of its classes whose packet characters in
Theorem~\ref{thm:general-cover-criterion} are multiplicity-free.
The proto-Gelfand covers are parametrized, up to the stated conjugations,
by the disjoint union of the \(E_T\), and
\[
 \mu(H)=q\min_{E_T\ne\varnothing}[T:D],
 \qquad q\leq\mu(H)\leq q[C:D].
\]
Both the minimum and its attaining classes are effectively computable.
\end{theorem}

\begin{proof}
By Theorems~\ref{thm:cover-normalform} and~\ref{thm:cover-existence},
every proto-Gelfand cover has Weyl image \(N\), translation lattice
\(T\) as above, and index \(q[T:D]\). There are finitely many such
lattices, obtained by listing the subgroups of the finite abelian
group \(C/D\), taking their inverse images in \(C\), and checking
\(N\)-stability there. This enumeration also applies when \(D\)
itself is not \(N\)-stable. For fixed \(T\), conjugation by \(z\in U_H\)
adds \(\delta_z\) to the cocycle. Formula~\eqref{eq:cover-data} shows
that two cocycles with the same \(T\) represent equivalent covers
precisely when their difference has this form.

To prove finiteness, let \(e\) be the least positive integer such
that \(eT\subseteq D\). For \(\beta\in Z_T\), put
\(b=\sum_{w\in N}\beta(w)\in A_T\). The cocycle identity gives
\[
 |N|\beta(l)=b-lb\qquad(l\in N).
\]
Since \(\beta|_P=0\), \(b\) is \(P\)-fixed. For a lift \(z\in Q\)
of \(b\), this means \(z-pz\in T\) for every \(p\in P\).
Thus \(ez\in U_H\) and \(e|N|\beta=\delta_{ez}\).
The subgroup \(Z_T\) of the finitely generated abelian group
\(\prod_{w\in N} A_T\) is finitely generated. Hence its quotient \(F_T\),
annihilated by \(e|N|\), is finite.
The cocycle equations, the equations \(\beta|_P=0\), and the conditions
defining \(U_H\) are integer linear equations in finitely presented
abelian groups. Smith normal form computes their kernels, the image
of \(U_H\), and representatives for \(F_T\). Applying
Theorem~\ref{thm:general-cover-criterion} to these representatives gives
\(E_T\). For an admissible profile the canonical cover contributes the
zero class for \(T=C\) by Theorem~\ref{thm:cover-existence}. The index
formula now gives the minimum and both bounds.
\end{proof}

\subsection{Covers of index two}\label{sec:double-covers}
\begin{corollary}[Parameters for double covers]
\label{cor:double-cover-classification}
Assume that the profile of \(\mathcal A\) is admissible. For \(q>2\)
there is no proto-Gelfand cover of index two. For \(q=1,2\) the
following finite tests give all such covers up to integral translations
preserving \(H\).
\begin{enumerate}[label=\textup{(\roman*)}]
\item If \(q=1\), choose a nonzero \(P\)-fixed element
\(t\in(C/D)[2]\), where \([2]\) denotes the subgroup killed by \(2\).
Let \(T_t\) be the inverse image of \(\langle t\rangle\) in \(C\).
Keep \(T_t\rtimes P\) precisely when it satisfies the two finite tests
of Corollary~\ref{cor:all-split-covers}. The candidates are distinct.
If \(\nu\) is the number of positive-step blocks having both even
size and even step, there are \(2^\nu-1\) candidate lattices.
\item If \(q=2\), there are no candidates unless \(D\) is \(N\)-stable.
If it is, choose \(\sigma\in N\setminus P\), set \(V=(Q/D)^P\),
and let \(s\) be the automorphism of \(V\) induced by \(\sigma\).
Take one representative \(b\) of each class in
\[
 B=\ker(1+s:V\to V)/(1-s)V.
\]
Define \(\beta_b(p)=0\) and \(\beta_b(\sigma p)=b\) for \(p\in P\).
Keep \(K(D,N,\beta_b)\) precisely when its packets in
Theorem~\ref{thm:general-cover-criterion} are multiplicity-free.
The candidates are indexed by the finite elementary abelian
\(2\)-group \(B\).
\end{enumerate}
\end{corollary}

\begin{proof}
The index identity \(2=q[T:D]\) leaves the two cases stated.
If \(q=1\), then \(N=P\), so the cocycle vanishes everywhere.
An index-two enlargement of \(D\) is generated modulo \(D\) by its
unique nonzero element \(t\), which must be \(P\)-fixed. Integral
translations preserve the translation lattice and cannot identify two
different choices of \(t\).

For the count, \(C/D\) is the direct sum of \(Q_B/d_BQ_B\) over
the positive-step blocks, with independent actions of \(\St_B\).
For odd \(d_B\) the summand has no element of order two. For even
\(d_B\), multiplication by \(d_B/2\) identifies \(Q_B/2Q_B\)
with the subgroup killed by \(2\). Modulo \(2\), \(Q_B\) gives
the even-sum subspace of \(\mathbb F_2^B\), whose \(\St_B\)-fixed
vectors are the constants of even sum. This gives dimension one
exactly for even \(|B|\). The total fixed subspace has dimension
\(\nu\), as claimed.

If \(q=2\), then \(T=D\), \(P\) is normal in \(N\), and
\(\sigma^2\in P\), so \(s^2=1\) on \(V\).
The cocycle identity and vanishing on \(P\) make \(\beta\) constant
on right \(P\)-cosets. Comparing \(p\sigma\) with its expression
\(\sigma p'\) shows that \(b=\beta(\sigma)\) is \(P\)-fixed.
The relation \(\beta(\sigma^2)=0\) gives \((1+s)b=0\).
Conversely these conditions define a cocycle on \(N/P\) with values
in \(V\), whose inflation is \(\beta_b\). Here \(U_H/D=V\);
hence translation changes \(b\) by precisely an element of \((1-s)V\).
This gives the stated parameter group. It is finitely generated, and
for \((1+s)b=0\) one has \(2b=(1-s)b\), so it is finite of exponent
dividing two. The two multiplicity tests now follow from the indicated
split and general criteria.
\end{proof}

If \(H\) itself is proto-Gelfand, Theorem~\ref{thm:cover-existence}
applied to \(H\) gives \(N=P\). In this case every candidate in
part~\textup{(i)} is proto-Gelfand by Lemma~\ref{lem:overgroup}.
In particular a double cover exists precisely when some positive-step
block has even size and even step.

\begin{theorem}[Double covers with unchanged Weyl image]
\label{thm:unchanged-projection-double}
Let \(H=D\rtimes P\) be in block form, suppose
\(N_{\mathcal A}=P\), and suppose that \(H\) is not proto-Gelfand.
Then \(H\) admits a proto-Gelfand double cover if and only if it has
two blocks of sizes \(a<b\) with the following properties:
\[
 b\ \hbox{is even},\qquad d_b=2,\qquad
 a\ \hbox{is odd},\qquad
 a=1\ \hbox{or}\ d_a\ \hbox{is odd}.
\]
Here \(d_a,d_b\) denote the steps of the smaller and larger blocks.
The cover is unique as a subgroup containing this \(H\). It is
\[
 \bigl(d_a Q_a\oplus T_b\bigr)\rtimes(\St_a\times\St_b),
 \qquad
 T_b=\{x\in Q_b:x_i\equiv x_j\pmod 2\text{ for all }i,j\}.
\]
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:cover-existence}, any proto-Gelfand cover has
Weyl image \(P=N_{\mathcal A}\). Since \(K\) contains \(H\), it
contains the pure lifts of \(P\), so \(K=T\rtimes P\), where
\(D\le T\le C_{\mathcal A}\) and \([T:D]=2\).
By Corollary~\ref{cor:double-cover-classification}, the nonzero class
in \(T/D\) restricts on each block of size \(s\) and positive step \(e\)
either to zero or to the constant residue \(e/2\). The latter is
possible only if both \(s\) and \(e\) are even. The saturation has
zero projection on a block of step zero.

If \(H\) has at least three blocks, its Weyl image \(P\) already
fails the Gelfand test at modulus one, by the standard-representation
calculation in Theorem~\ref{thm:classification}. A one-block \(H\)
is itself proto-Gelfand. For two blocks of equal size, the two
modulus-three colorings obtained by interchanging the constant colors
\(0\) and \(1\) on the blocks annihilate \(C_{\mathcal A}\), hence
also \(T\). They are \(\St_n\)-conjugate but are in distinct
\(P\)-orbits even up to global shift. This violates
Corollary~\ref{cor:split-little}(a).

Now let \(a<b\). As \(H\) is not proto-Gelfand,
Theorem~\ref{thm:classification} gives \(d_b\ne1\).
If \(d_b=0\), take \(m=2\). If an odd prime \(p\) divides \(d_b\),
take \(m=p\): every coordinate of the projection of \(T\) to the
large block is divisible by \(p\), since twice this projection lies
in \(d_bQ_b\). If \(4\mid d_b\) with \(d_b>0\), the same argument
gives even large-block coordinates, and we take \(m=2\). In each
case the image of \(T\) on the large block is zero. Put \(a\) entries
of color \(1\) in the large block, leaving every other entry zero,
and compare this with putting the \(a\) entries of color \(1\) in
the small block. Both colorings annihilate \(T\), as their small
blocks are monochromatic and vectors in \(T\) have sum zero on
each block. They lie in the same \(\St_n\)-orbit but in different
\(P\)-orbits: only the second is constant on the large block.
Thus \(d_b=2\). If \(T/D\) restricts trivially to the large block,
the same obstruction applies modulo two. Consequently \(b\) is even
and its restriction is the all-ones class.

At modulus two the preceding two colorings still annihilate \(T\)
if \(a\) is even: on the all-ones large-block class their evaluations
are \((-1)^a\) and \(1\), respectively. Hence \(a\) is odd and
\(T/D\) has zero restriction on the small block. This determines
\(T=d_a Q_a\oplus T_b\) uniquely. If \(a\ge3\) and \(d_a\) is even
(including zero), compare a coloring with two entries of color \(1\)
in the small block and one with two such entries in the large block,
taking all other entries zero. Both annihilate \(T\). Their total
color multiplicities agree and admit no nonzero shift since
\(n=a+b\) is odd. Their small-block multiplicities distinguish the
two \(P\)-orbits. This proves necessity.

Conversely, suppose the displayed conditions hold and take the stated
\(T\). Since \(b\) is even, \(T_b/2Q_b\) has order two, so the
resulting subgroup is a double cover. At odd modulus \(m\),
\(2Q_b\) and \(Q_b\) have the same image. Since
\(2Q_b\subseteq T_b\subseteq Q_b\), the double cover has the same
image as the reflection subgroup
\((d_aQ_a\oplus Q_b)\rtimes(\St_a\times\St_b)\).
Its larger block has step one, so Theorem~\ref{thm:classification}
gives the Gelfand property for this common image.
At even modulus let \(V=\{0,m/2\}\le\mathbb Z/m\mathbb Z\), and let
\(U\) be the kernel of multiplication by \(d_a\) on
\(\mathbb Z/m\mathbb Z\) when \(a>1\). For \(a=1\) use \(U=\{0\}\).
In both cases \(U\cap V=0\). A coloring annihilates \(T\) precisely
when its small-block colors lie in one \(U\)-coset, and its
large-block colors lie in one \(V\)-coset with both multiplicities
even. Indeed, \(2Q_b\) forces the coset condition, and evaluation on
a vector of sum zero with every coordinate odd gives
\((-1)^k\), where \(k\) is the multiplicity of either one of the two
colors. Such a vector can be taken as \((1,\ldots,1,1-b)\). Its
class generates \(T_b/2Q_b\), and the two multiplicities have the
same parity since \(b\) is even.

Consider two such colorings in the same \(\St_n\)-orbit of
characters. Apply a global shift to align their total color
multiplicities. The large-block \(V\)-coset \(R\) is uniquely
determined: it contains at least \(b\) entries and all other cosets
together contain at most \(a<b\). Every entry outside \(R\) belongs
to the small block. If one such entry occurs, it determines the
small-block \(U\)-coset, which intersects \(R\) in at most one color.
The number of entries still needed to fill the small block now
determines its entire multiset. If no entry occurs outside \(R\),
the small block is monochromatic since \(U\cap V=0\). Its color is
the unique one of odd total multiplicity, as \(a\) is odd and both
large-block multiplicities are even. In both cases the two colorings
are \(P\)-conjugate.

Finally, a global shift preserving the total multiplicities must
preserve \(R\), hence belongs to \(V\). Its nonzero element would
pair all colors with equal multiplicities, contradicting that
\(a+b\) is odd. Thus the stabilizers of a character preserve each
color separately. Writing \(a_t,b_t\) for its multiplicities in
the two blocks, the stabilizer pair is the product over all colors
\(t\) of \((\St_{a_t+b_t},\St_{a_t}\times\St_{b_t})\).
Each factor is Gelfand by the Pieri rule.
Corollary~\ref{cor:split-little} and congruence reduction complete
the proof.
\end{proof}

\begin{theorem}[Double covers with larger Weyl image]
\label{thm:larger-projection-double}
Let \(H=D\rtimes P\) be in block form and suppose
\([N_{\mathcal A}:P]=2\). Then \(H\) admits a proto-Gelfand double
cover if and only if every nonsingleton block of \(H\) has step one
and the profile of \(\mathcal A\) belongs to
Table~\ref{tab:admissible-profiles}. All such covers are obtained from
\(C_{\mathcal A}\rtimes N_{\mathcal A}\) by extended translations
preserving \(H\).
\end{theorem}

\begin{proof}
Suppose \(K\) is such a cover. By Theorems~\ref{thm:cover-normalform}
and~\ref{thm:cover-existence}, the Weyl image of \(K\) is
\(N_{\mathcal A}\), and \(K\cap Q_n=D\). In particular,
\(D\) is \(N_{\mathcal A}\)-stable. The reduced profile of \(H\)
occurs in Table~\ref{tab:admissible-profiles}.
Let \(Z\) be the set of coordinates outside the positive-step blocks.
By Proposition~\ref{prop:index-bounds}, the permutation index
\([N_{\mathcal A}:P]\) is the product of
the factorials of the multiplicities of the positive block sizes
and the index of the original Young subgroup on \(Z\).
If the Young subgroup on \(Z\) is proper, it preserves a block of
size \(j\) with \(1\le j<|Z|\). Its index is at least
\(\binom{|Z|}{j}\ge |Z|\).
Thus the nontrivial coset of \(P\) in \(N_{\mathcal A}\) has a
representative that exchanges two positive-step blocks of equal size
or interchanges two zero-step singleton blocks.

In the first case let \(s\ge2\) be the repeated positive block size.
Consulting Table~\ref{tab:admissible-profiles}, the reduced profile is
\(s^2\) or \((1,s^2)\). In particular there is at most one coordinate
outside these blocks. Their steps coincide, say with common value
\(d\), by stability of \(D\). Choose a coordinate-matching involution
\(\sigma\) exchanging the two blocks and fixing the remaining
coordinate if present. Take a lift \((v,\sigma)\in K\).
Its square gives \((1+\sigma)v\in D\); if there is a remaining coordinate,
this forces \(v\) to vanish there. Since \(H\) has index two in \(K\),
it is normal, so \((1-p)v\in D\) for every \(p\in P\).
Choose \(z\in\mathbb Z^n\) equal to \(-v\) on the first block and zero
elsewhere, and subtract its coordinate mean to obtain \(c\in P_n\).
Then \((1-p)c=(1-p)z\in D\) for \(p\in P\), and
\(v+(1-\sigma)c\in D\): it is zero on the first block and on the
remaining coordinates, and equals \((1+\sigma)v\) on the second.
Consequently \(\alpha_c\) preserves \(H\) and carries \(K\) to
\(D\rtimes N_{\mathcal A}\). If \(d>1\), take a prime \(p\mid d\),
so \(D\) has zero image at this modulus. Compare a coloring having
two entries of color \(1\) in one \(s\)-block with a coloring having
one entry of color \(1\) in each \(s\)-block; take all other entries
zero. They have the same total multiplicities. Their unordered pairs
of within-block color multiplicity patterns are different, even after
a global shift: in the second coloring both blocks are mixed, whereas
in the first at least one is monochromatic. This violates
Corollary~\ref{cor:split-little}(a). Thus \(d=1\).

In the second case the original zero-step blocks are two singletons and
all positive block sizes are distinct. The only reduced profiles allowed
by the table are \((1,1)\) and \((1,1,t)\) with \(t>2\).
For the latter let \(d\) be the step of the \(t\)-block \(B\), let
\(\sigma\) interchange the two singletons, and choose a lift
\((v,\sigma)\in K\). Again \((1+\sigma)v\in D\) and
\((1-p)v\in D\) for \(p\in P=\St_B\). The components of \(v\)
on the two singletons sum to zero. On \(B\) its coordinates have a
common residue \(e\) modulo \(d\), with \(2e=0\bmod d\).
If a prime \(\ell\) divides \(d\), take modulus \(\ell\).
The image of \(D\) vanishes. Compare two weights with two entries
of color \(1\), putting both on the singletons in the first and both
in \(B\) in the second. Their common total multiplicities allow no
nonzero global shift since \(t>2\); the two weights lie in distinct
\(N_{\mathcal A}\)-orbits in the same \(\St_n\)-orbit. For both
weights the stabilizer in \(N_{\mathcal A}=\langle\sigma\rangle
\times P\) is generated by \(\sigma\) and the stabilizer in \(P\).
The affine stabilizer character of Proposition~\ref{prop:affine-little}
is trivial on the latter group because \(K\) contains its pure lifts.
It is trivial on \(\sigma\) as well: the sum of the two singleton
coordinates of \(v\) is zero, and the sum of the two selected
coordinates on \(B\) is \(2e=0\bmod\ell\).
Both induced summands in the Mackey packet therefore contain the
trivial character, contradicting multiplicity-freeness. Hence \(d=1\).

In each case every nonsingleton block has step one. Conversely, under
this hypothesis \(D=C_{\mathcal A}\), and the admissibility of the
profile yields \(C_{\mathcal A}\rtimes N_{\mathcal A}\) as a
proto-Gelfand cover of index two. By the proof of
Proposition~\ref{prop:cover-splitting}, the extended translation
that splits a cover preserves \(H\). Theorem~\ref{thm:cover-classification}
identifies the resulting split proto-Gelfand cover with
\(C_{\mathcal A}\rtimes N_{\mathcal A}\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:intro}\ref{item:main-double}]
For any proto-Gelfand double cover, \eqref{eq:cover-index-necessary}
gives \(2=q[T:D]\). If \(H\) is proto-Gelfand, then \(q=1\).
By Corollary~\ref{cor:double-cover-classification} and
Lemma~\ref{lem:overgroup}, a double cover exists exactly when a block
has even size and positive even step. Theorem~\ref{thm:classification}
allows only a single block or two unequal blocks with larger-block
step one. This gives \textup{(a)}. In either configuration exactly
one block contributes to the fixed two-torsion, so there is a single
nonzero fixed class and a unique cover.

If \(q=1\) and \(H\) is not proto-Gelfand,
Theorem~\ref{thm:unchanged-projection-double} gives \textup{(b)} and
its unique cover. Conversely, the steps in \textup{(b)} give
\(\mathcal A=\mathcal B\), so the unequal sizes imply \(N=P\).
Theorem~\ref{thm:classification} shows that \(H\) fails to be
proto-Gelfand because the larger block has step two.

For \(q=2\), Theorem~\ref{thm:larger-projection-double} requires
step one on every nonsingleton block. Then \(\mathcal A=\mathcal B\)
and \(q=\prod_s c_s!\), where \(c_s\) counts the blocks of size \(s\).
Thus one size occurs twice and every other size occurs at most once.
The profiles in Table~\ref{tab:admissible-profiles} with this property
are exactly the three in \textup{(c)}. For each of them the same
theorem gives existence and conjugacy under extended translations.

In \textup{(a)}, \(H\) itself is proto-Gelfand, so \(\mu(H)=1\).
In \textup{(b)}, \(H\) fails to be proto-Gelfand and its double
cover attains \(\mu(H)=2\). In \textup{(c)},
\eqref{eq:cover-index-necessary} gives \(\mu(H)\ge q=2\),
and the canonical cover attains this bound.
\end{proof}

In Theorem~\ref{thm:intro}\ref{item:main-double}\textup{(c)} one can also count
the classes under integral translations preserving \(H\). Since \(D=C\),
block sums identify \(Q_n/D\) with the integer tuples of total sum
zero indexed by the blocks. The group \(P\) fixes every tuple. Write
\(\tau\) for the involution exchanging the two equal blocks.
By Corollary~\ref{cor:double-cover-classification}, the elements of
\(\ker(1+\tau)\) parametrize the distinct embedded double covers
by the translation coset of a lift of \(\tau\). Each is carried to
\(C\rtimes N\) by an extended translation
(Proposition~\ref{prop:cover-splitting}), so each is proto-Gelfand.
For \((s,s)\) the block sums are \((u,-u)\). Here \(\tau\) negates
\(u\), so even and odd \(u\) give the two integral translation
classes. In particular this includes the two singletons in affine
rank one. For either three-block profile the sums on the
exchanged blocks are free coordinates in \(\mathbb Z^2\).
Their anti-diagonal is both \(\ker(1+\tau)\) and \((1-\tau)(Q_n/D)\),
giving a single integral translation class.

For an explicit instance of the two integral translation classes, take
\(\mathcal B=\{\{1,2\},\{3,4\}\}\), \(H=H_{\mathcal B}\), and
\(\tau=(13)(24)\). Representatives are
\[
 K_0=\langle H,(0,\tau)\rangle,\qquad
 K_1=\langle H,(e_1-e_3,\tau)\rangle .
\]
Their lifts of \(\tau\) have first-block sums \(0\) and \(1\),
respectively. Conjugation by \(z\in Q_4\) changes this sum by
\(2(z_1+z_2)\), so the two covers lie in different integral
translation classes. The coweight \(c=(3,-1,-1,-1)/4\) satisfies
\(c-\tau c=e_1-e_3\). For every \(p\in P_{\mathcal B}\) the vector
\(c-pc\) has sum zero on each block. Thus \(\alpha_c\) preserves
\(H\) and takes \(K_0\) to \(K_1\).

\subsection{Closed formulas for two-block families}

\begin{proposition}[Unbounded minimum index in affine rank two]
\label{prop:unbounded-cover-index}
Let \(B=\{2,3\}\) and \(H_d=dQ_B\rtimes\St_B\le\AffSt_3\), where
\(d\ge1\). Its only proto-Gelfand finite cover is
\(H_1=Q_B\rtimes\St_B\), and \(\mu(H_d)=d\).
\end{proposition}

\begin{proof}
The saturated partition has sizes \((1,2)\) and
\(P=N=\St_B\). Hence the Weyl image of every proto-Gelfand
cover is \(P\). In Theorem~\ref{thm:cover-normalform} the cocycle
vanishes on \(P\), so the cover splits in the given coordinates.
The translation lattice lies between \(dQ_B\) and \(Q_B\). Since
\(Q_B\) has rank one, it is \(eQ_B\) for some divisor \(e\) of \(d\).
The cover is therefore \(H_e\). Theorem~\ref{thm:classification}
requires the larger block to have step one, so \(e=1\).
Finally \([H_1:H_d]=[Q_B:dQ_B]=d\).
\end{proof}

\begin{proposition}[A singleton and a scaled block]
\label{prop:singleton-scaled-minimum}
Let \(B\) consist of \(b\ge3\) of the \(b+1\) coordinates, and
let \(H=dQ_B\rtimes\St_B\), \(d\ge1\). For \(k\ge1\) put
\[
 T_k=\{x\in Q_B:x_i\equiv x_j\pmod{k}\text{ for all }i,j\in B\}.
\]
The proto-Gelfand finite covers of \(H\) are precisely
\(T_k\rtimes\St_B\) for \(k\mid\gcd(b,d)\), and
\[
 \mu(H)=\frac{d^{\,b-1}}{\gcd(b,d)^{\,b-2}}.
\]
\end{proposition}
\begin{proof}
Since \(N=P=\St_B\), the cover data of any proto-Gelfand cover have
the form \(T\rtimes\St_B\) with \(dQ_B\le T\le Q_B\).
Fix distinct \(i,j\in B\), and let \(k\) be the order of
\(e_i-e_j+T\) in \(Q_B/T\). By \(\St_B\)-symmetry, each root in
\(Q_B\) has order \(k\) modulo \(T\), and \(k\mid d\) since
\(dQ_B\subseteq T\). For \(x\in T\),
\((1-(ij))x=(x_i-x_j)(e_i-e_j)\in T\), so
\(kQ_B\le T\le T_k\). Modulo \(kQ_B\), the map sending \(x\) to its
common residue gives an isomorphism of \(T_k/kQ_B\) onto
\(\{r\in\mathbb Z/k\mathbb Z:br=0\}\). Write \(v\) for the order of
\(T/kQ_B\); its image is the subgroup of residues divisible by \(k/v\).
If \(v<k\), consider at modulus \(k\) the coloring having value \(v\)
on the singleton and zero elsewhere, and the coloring obtained by
moving that entry into \(B\). Both annihilate \(T\), since
\(vx_i\equiv0\pmod k\) for every \(x\in T\). They lie in different
\(P\)-orbits even after global shifts: one is constant on \(B\)
and the other is not. Thus \(v=k\) is necessary. It forces
\(k\mid b\) and \(T=T_k\).

Conversely, fix \(k\mid\gcd(b,d)\) and a modulus \(m\). A list of
\(b\) colors \(z_i\in\mathbb Z/m\mathbb Z\) annihilates \(T_k\)
exactly when its entries lie in one coset of the subgroup killed by
\(k\) and \(\sum_{i\in B}z_i=bz_\ell\) for one (hence every)
\(\ell\in B\). Indeed, \(T_k\) is generated by \(kQ_B\) and the vector
having entries \(1\) except for entry \(1-b\) at \(\ell\).
In a list of \(b+1\) colors, if either of two positions can be omitted
to leave an admissible list of length \(b\), the two remaining lists
share a position \(\ell\). Their sums both equal \(bz_\ell\), so the two
omitted colors agree. Thus the multiset determines a unique admissible
singleton color whenever one exists. This gives one \(P\)-orbit in
each ambient orbit meeting the annihilator. A global shift preserving
the multiset fixes the unique admissible singleton color, hence is
zero. The two stabilizers therefore differ only on the class of the
singleton color, where their pair is
\((\St_e,\St_{e-1})\) for its multiplicity \(e\).
This pair is Gelfand by the Pieri rule.
Corollary~\ref{cor:all-split-covers} proves sufficiency.
The index of \(T_k\) over \(dQ_B\) is
\(d^{b-1}/k^{b-2}\), since \([T_k:kQ_B]=k\). Its minimum is attained
at \(k=\gcd(b,d)\).
\end{proof}

\begin{corollary}[A finite block and a scaled block]
\label{cor:finite-scaled-index}
Let \(H=\St_a\times(dQ_B\rtimes\St_B)\), where \(2\leq a<b=|B|\)
and \(d\ge1\). Its unique proto-Gelfand finite cover is
\(\St_a\times(Q_B\rtimes\St_B)\), of index \(d^{\,b-1}\).
\end{corollary}
\begin{proof}
The reduced profile is \((1^a,b)\), and its block normalizer equals
\(P=\St_a\times\St_B\). Hence every proto-Gelfand cover is
\(T\rtimes P\) with \(dQ_B\le T\le Q_B\). If \(T\ne Q_B\), let
\(k>1\) be the order of the class of a root in \(Q_B/T\);
the order is independent of the root by \(\St_B\)-symmetry.
As in the preceding proof, the coordinates on \(B\) of each element
of \(T\) are congruent modulo \(k\). At modulus \(k\), place the
entries \(1,-1\) in two positions of the small block and put zero
elsewhere. Compare this with the coloring placing both entries in
the large block. Both characters annihilate \(T\), and they are
\(\St_{a+b}\)-conjugate. Only the first coloring is constant on \(B\),
since \(b\ge3\); this property is invariant under \(P\) and global
color shifts. Thus the split orbit condition fails. The remaining
cover with \(T=Q_B\) is proto-Gelfand by
Theorem~\ref{thm:classification}.
\end{proof}

\begin{example}[Canonical and minimum cover indices]
Table~\ref{tab:cover-index-examples} compares the index of the
canonical overgroup \(K_{\mathcal A}=C_{\mathcal A}\rtimes N_{\mathcal A}\)
with the minimum \(\mu(H)\). The last column asks whether a
proto-Gelfand cover has index exactly two.
\begin{table}[htbp]
\centering
\caption{Cover indices for selected original block sizes and
steps, listed in corresponding order.}\label{tab:cover-index-examples}
\smallskip
\begin{tabular}{@{}llrrc@{}}
\toprule
Block sizes & Steps & \([K_{\mathcal A}:H]\) & \(\mu(H)\) & Double cover\\
\midrule
\((4)\)       & \((2)\)     & \(8\)  & \(1\)      & yes\\
\((3,4)\)     & \((3,2)\)   & \(72\) & \(2\)      & yes\\
\((2,2)\)     & \((1,1)\)   & \(2\)  & \(2\)      & yes\\
\((1,4)\)     & \((0,4)\)   & \(64\) & \(4\)      & no\\
\((2,4)\)     & \((0,4)\)   & \(64\) & \(64\)     & no\\
\((1,1,2)\)   & \((0,0,1)\) & \(2\)  & \(\infty\) & no\\
\bottomrule
\end{tabular}
\end{table}
For \((3,4)\), the double cover keeps \(3Q_3\) on the smaller block
and adjoins \((1,1,1,-3)\) to \(2Q_4\) on the larger block. For
\((1,4)\), Proposition~\ref{prop:singleton-scaled-minimum} gives
the three lattice indices \(64,16,4\) for \(T_1,T_2,T_4\) over
\(4Q_4\). The archive independently counts the corresponding residue
classes in \(Q_4/4Q_4\). Replacing the singleton by a finite block
of size two forces the full lattice \(Q_4\) by
Corollary~\ref{cor:finite-scaled-index}. For \((1,1,2)\), the canonical
overgroup has index two and fails the Gelfand test modulo three by
Example~\ref{ex:optimal-modulus}. This profile has \(c=t=2\) in the
\((1^c,t)\) family of Table~\ref{tab:admissible-profiles}, which requires
\(c<t\). Theorem~\ref{thm:cover-existence} therefore gives
\(\mu(H)=\infty\).
\end{example}

\end{document}